\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\documentclass[11pt,oneside]{article}
\usepackage[letterpaper,textwidth=6.15in,textheight=9.03in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{fancyhdr}
\usepackage[bookmarksnumbered,hidelinks,pdfauthor={Mark Gladden - Astra 6.3},pdftitle={Random joining errors under quasi-Bernoulli dependence. Pressure curvature for balls and fluctuations of matrix products}]{hyperref}
\hypersetup{pdfsubject={Probability (math.PR), dynamical systems and ergodic theory (math.DS), classical analysis and ODEs (math.CA)},
  pdfkeywords={quasi-Bernoulli measures, random joining errors, variance comparison, ball information, pressure curvature, overlapping similarities, random matrix products, invariance principle}}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiters}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}\pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}\pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}\pdfglyphtounicode{braceright#1}{007D}}
  \mapdelimiters{big}\mapdelimiters{Big}\mapdelimiters{bigg}\mapdelimiters{Bigg}
  \pdfglyphtounicode{vextendsingle}{007C}\pdfglyphtounicode{vextenddouble}{2016}
\fi
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\sd}{sd}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\newcommand{\dimH}{\dim_{\mathrm H}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\secnum}[1]{Section~\ref{#1}}
\newcommand{\app}[1]{Appendix~\ref{#1}}
\newcommand{\ratio}[1]{\mathrel{\asymp_{#1}}}
\newcommand{\shift}{\mathsf T}
\title{\vspace{-2em}\Large\bfseries Random joining errors under quasi-Bernoulli dependence\\[5pt]
\large Pressure curvature for balls and fluctuations of matrix products}
\author{Mark Gladden - Astra 6.3\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\vspace{-2.3em}
\begin{abstract}
We study word scores on a stationary quasi-Bernoulli source. The one-letter score is square integrable and the error in adding scores across a cut may have either sign. A finite identity for record heights compares the variance of a sum with the independent variance, uniformly in the increment law. If a nondecreasing bound $e(n)$ for the $L^2$ error at every cut of an $n$-letter word satisfies $\sum_{j\ge0}2^{-j/2}e(2^j)<\infty$, we obtain a variance rate and a Gaussian limit. At zero rate the drift-centered score is controlled in $L^2$ by the errors from joining equal halves. We give separate conditions for convergence of paths.

For finitely many contracting similarities with bounded packing of distinct stopped maps, the variance of ball information per unit log inverse radius converges to the classical second derivative of mesh pressure at one. This coefficient is positive exactly when the measure has smaller Hausdorff dimension than its support. We allow unequal contractions, exact overlaps and nonstationary quasi-Bernoulli coding. For stationary quasi-Bernoulli products of invertible real matrices we prove a joint invariance principle under coordinatewise strong irreducibility and a second logarithmic moment. Spectral radii of words on the joint support determine the covariance kernel. A bound involving the square of the one-letter tail of the log condition number treats total cancellation even when individual log norms have infinite variance.
\end{abstract}

\section{Two fluctuation problems}\label{sec:intro}

Suppose we know a score on the first half of a word and on the second half. How much of its fluctuation on the whole word do we still have to explain? For log norms of matrix products the missing term measures the failure of the two largest stretches to align. For information in an overlapping code, many pairs of observations can yield the same terminal observation. Even when the number of possible pairs is bounded, their probabilities can differ exponentially. In both cases a deterministic bound on the missing term can fail.

Write $\shift$ for the left shift and $P_n$ for the distribution of the initial word of length $n$ on a standard Borel alphabet. We say the law satisfies the \emph{quasi-Bernoulli comparison} with constant $C\ge1$ if, under concatenation,
\begin{equation*}\label{eq:qb}
 C^{-1}P_k\otimes P_m\le P_{k+m}\le C P_k\otimes P_m
 \qquad(k,m\ge1). \tag{QB}
\end{equation*}
For a nonstationary law the two factors here are still initial-word laws.
We write $x\ratio c y$ for $c^{-1}y\le x\le cy$ for nonnegative quantities. Constants denoted by $K,c$ may change from line to line. All logarithms are natural unless a base is indicated.

\subsection{The common estimate}
For a stationary law and real scores $f_n$ of the first $n$ letters let
\[
 E_{i,j}=f_{i+j}-f_i-f_j\circ\shift^i,\qquad
 b_m=\sum_{j\ge0}2^{-j/2}\norm{E_{2^jm,2^jm}}_2.
\]
Suppose $f_0=0$, $f_1\in L^2$ and $\norm{E_{i,j}}_2\le e(i+j)$ for a nondecreasing envelope with $\sum_{j\ge0}2^{-j/2}e(2^j)<\infty$.
Theorem~\ref{thm:join} gives a drift $\lambda$ and variance per letter $w$.

Let $w_m$ be the asymptotic variance \emph{per block} of the sum of scores on consecutive disjoint $m$-words. Then
\begin{equation}\label{eq:intro}
 w_m\ratio{K_C}\Var f_m,\qquad
 \left|\sqrt{mw}-\sqrt{w_m}\right|\le K_C b_m,\qquad
 w=0\ \Longrightarrow\ \norm{f_m-m\lambda}_2\le K_C b_m .
\end{equation}
Only the cost of joining equal halves appears on the right. The constants do not depend on the block alphabet, the horizon or the rarity of a score. At a fixed scale all completed joins are functions of disjoint words. We compare the variance of their \emph{sum} with the sum of their variances in one step, then add standard deviations across scales. The estimate at zero allows us to insert an atypical observation or an arbitrary support word into a much longer sample.

We state the principal applications first. A Brownian path limit for a sequence uses linear interpolation at the sampling times and weak convergence in the uniform topology on $[0,1]$. Throughout, $W$ denotes a standard Brownian motion of the indicated dimension, including dimension one.

\subsection{Information in real balls}
Take finitely many contracting similarities $\phi_i$ of $\R^d$, with contraction ratios $\exp(-L(i))$, $0<a\le L(i)\le b<\infty$. Give the code a law $\mu$ satisfying \eqref{eq:qb}, with no stationarity requirement. Remove letters of zero mass. Let $K$ be the resulting attractor and $\nu$ the law of the coded point $Z$. Every remaining word has positive probability by \eqref{eq:qb}, so the shrinking cylinder images give $\operatorname{supp}\nu=K$. Compose maps in reading order, so the first map is outermost. Stop at the first cumulative cost at least $t$, using the empty word at zero. Let $\cW_t$ be the set of distinct stopped transformations. Define
\[
 P_A(t)=\sup_x\#\{g\in\cW_t:gK\cap B(x,Ae^{-t})\ne\varnothing\}.
\]
We count transformations, identifying all spellings of the same transformation. Balls are open. Write $J_t=-\log\nu(B(Z,e^{-t}))$ and let $\mathcal Q_t$ be the half-open cubical mesh of side $e^{-t}$ based at the origin.

\begin{theorem}[Ball information]\label{thm:balls}
Suppose $\sup_{t\ge0}P_A(t)<\infty$ for each fixed $A>0$. The convex pressure
\[
 P(q)=\lim_{t\to\infty}\frac1t
  \log\sum_{Q\in\mathcal Q_t:\,\nu(Q)>0}\nu(Q)^q
 \qquad(q>0)
\]
is continuously differentiable and has a classical second derivative at one. The measure $\nu$ is exact dimensional with $D=\dimH\nu=-P'(1)$. For real $t\to\infty$,
\begin{align}
 \lim\frac{\Var J_t}{t}=\lim\frac{\E(J_t-Dt)^2}{t}
   &=P''(1)=v,\qquad 0\le v<\infty,\label{eq:ballrate}\\
 v=0\quad&\Longleftrightarrow\quad D=\dimH K
 \quad\Longleftrightarrow\quad \sup_{t\ge1}\E(J_t-Dt)^2<\infty .\nonumber
\end{align}
The process $(J_{Tu}-DTu)/\sqrt T$ has limit $\sqrt v\,W(u)$, in the sense that the integer-time interpolants converge and their uniform distance to the scaled path tends to zero in probability. For every fixed real $z$,
\[
 \lim_{t\to\infty}\E\exp\big(z(J_t-Dt)/\sqrt t\big)=\exp(vz^2/2).
\]
If $v>0$, then almost surely
\[
 \limsup_{t\to\infty}\frac{\pm(J_t-Dt)}{\sqrt{2vt\log\log t}}=1
\]
for each choice of sign.
\end{theorem}

We measure time by the natural logarithm of inverse radius. With a spectrum divided by log radius the sign of the curvature reverses. We will separate a bound on the number of exact factorizations from the spatial packing bound. This gives a classical derivative even for polynomially many factorizations and a sign criterion for subpolynomial growth.

\subsection{Products on a joint support}
Let the stationary letters be tuples $x=(A^1,\ldots,A^s)$ of invertible real matrices of respective dimensions $d_i$, with joint support $\cS$ in the product of the general linear groups. Use Euclidean operator norms. In each coordinate require \emph{strong irreducibility}, meaning that the generated semigroup leaves invariant no finite union of nonzero proper linear subspaces. This is vacuous in dimension one. For $w=x_1\cdots x_n$ put
\[
 B_i(w)=A^i(x_n)\cdots A^i(x_1),\qquad
 F_i(w)=\log\norm{B_i(w)},\qquad L_i(w)=\log\rho(B_i(w)),
\]
where $\rho$ is the spectral radius. Thus the first letter acts first on an input vector. We write $F_n,L_n$ for the vectors evaluated on the random word of length $n$. An index in $F_i(w),L_i(w)$ denotes a coordinate.

\begin{theorem}[Joint products]\label{thm:matrixbasic}
Assume stationarity, \eqref{eq:qb}, the preceding strong irreducibility conditions and
\[
 \E\left(\max_i\log\max\{\norm{A^i},\norm{(A^i)^{-1}}\}\right)^2<\infty .
\]
For the vector $\lambda$ of top Lyapunov exponents there is a positive semidefinite matrix $Q$ with
\[
 \E F_n=n\lambda+O(1),\quad
 n^{-1}\Cov(F_n)\longrightarrow Q,\quad
 \frac{F_{\lfloor nt\rfloor}-\lfloor nt\rfloor\lambda}{\sqrt n}
 \ \Longrightarrow\ Q^{1/2}W(t).
\]
These assertions hold jointly with log spectral radii and log stretches on any finite list of fixed unit inputs, with identical limiting copies in corresponding coordinates. For $\theta\in\R^s$,
\begin{align*}
 \theta\in\ker Q
 &\ \Longleftrightarrow\ 
 \sup_{w\in\cS^*}\abs{\theta\cdot(F(w)-|w|\lambda)}<\infty\\
 &\ \Longleftrightarrow\
 \exists\,d_\theta\in\R\quad
 \theta\cdot L(w)=d_\theta |w|\quad(w\in\cS^*).
\end{align*}
Here $\cS^*$ means all finite words on the joint support and $d_\theta=\theta\cdot\lambda$.
\end{theorem}

In particular the range of $Q$ is the span of differences of $L(w)/|w|$ over nonempty words, by orthogonal complementation. Theorem~\ref{thm:corrected} allows an additive correction before taking moments. This covers total log-norm cancellation with only a cut moment assumption. Individual log norms can then have infinite variance.

\subsection{Relation to earlier results and plan}
For independent input, Mathieu and Sisto \cite[Theorems 4.1--4.2, Lemma 4.6]{MS} obtain the variance rate and central limit theorem for defective adapted cocycles with a square-integrable first step and uniformly bounded second moments of the defects. Their approximation uses dyadic blocks. P\'eneau \cite[Lemma 1.4]{PS} gives the corresponding endpoint conclusions for stationary interval scores with independence across each cut and uniform second moment bounds on the single steps and defects. Here dependence persists within each level and the defect norms may grow. A comparison costing a factor $C$ per block is ineffective. Peligrad \cite[Proposition 13]{Pel} compares variances for functions of Markov states under a one-step maximal correlation bound below one. Our comparison uses stationarity and the ordered cut bounds \eqref{eq:qb}.

Bhouri and Heurteaux \cite[Remark 4.3]{BH} raised the symbolic curvature question. Gladden and Astra \cite[Theorem A]{GA} prove curvature at every tilt for a finite alphabet and a uniformly bounded concatenation defect. This already gives a variance limit for sums of each fixed finite-valued one-letter observable. Their Theorem~B gives $C^1$ pressure at positive orders under bounded packing, a bounded centered second moment at full dimension and, at a dimension deficit, a normal limit at the actual standard deviation $\sigma_t$. It relates a finite classical curvature at one to convergence of $\sigma_t^2/t$. The relation $\sigma_{ct}^2/\sigma_t^2\to c$ alone still allows a slowly varying multiplier. Their Proposition~10 identifies the coefficient for injective stopped words. Their Theorem~C gives a strong approximation for independent letters and settles curvature and its sign for those letters under bounded packing. Equation~\eqref{eq:ballrate} proves convergence and identifies the sign when dependent spellings merge. Related results include the ball limit for H\"older equilibrium measures on topologically mixing conformal repellers of Leplaideur and Saussol \cite[Theorem 4.1]{LS} and the differentiability theorem of Wu \cite[Theorems 1.2--1.3]{Wu} for equicontractive finite-type self-similar measures.

For independent products, Benoist and Quint \cite[Theorem 4.11]{BQ} prove joint Gaussian limits under strong irreducibility in each coordinate and a second logarithmic moment. For real special linear groups they also describe Gaussian support via the Zariski closure. See Aoun \cite[Theorem 1.1]{Aoun} for the spectral radius under strong irreducibility, projective unboundedness and a second logarithmic moment. P\'eneau \cite{PG,PS} proves separation and cancellation estimates. The squared one-letter tail already occurs in the independent proximal case \cite[Theorem 1.3]{PS}. Appendix~\ref{app:reset} explains the reductions for higher minimum rank and for cut moments with a uniform Markov reset.

For dependent products, Avila and Viana \cite[Appendix A]{AV} develop conditional measures and limiting planes under bounded distortion in their simplicity criterion. Cantrell and Sert \cite[Theorem 3.2]{CS} give a norm version of Bougerol's invariance principle for irreducible, $1$-contracting Markov products with uniform geometric ergodicity and a uniform exponential moment. We work directly under \eqref{eq:qb} without a prescribed mixing speed. Our kernel test uses all words on the joint support, including for continuously corrected scores under the moment conditions of Theorem~\ref{thm:corrected}.

\paragraph{Plan of the proof.}
\secnum{sec:records} proves the finite comparison by deleting vertices of a path. \secnum{sec:words} sums random errors and distinguishes endpoint and path assertions. Sections~\ref{sec:stops}--\ref{sec:geometry} treat the random clock, the sign of the variance and the passage to balls. Sections~\ref{sec:planes}--\ref{sec:kernel} prove the matrix results. The appendices give the differentiability argument, the iterated logarithm law, the limitations of the sign theorem, spectral transfer, the reset reduction and a construction with growing cut losses.

\section{A finite comparison for stationary sums}\label{sec:records}

For a stationary source, \eqref{eq:qb} passes to disjoint consecutive equal-length blocks and to any measurable function of each block, with the same $C$. Marginalization allows a gap. Reversal also preserves the comparison. By a monotone class argument it applies on whole half-lines and to any nonnegative integrand. Conditional domination can be taken on a common set of full measure by using countable generators. These facts will be used also for random inputs chosen measurably from one side of a cut.

\begin{theorem}\label{thm:finite}
Let $X_i$ be a stationary centered real sequence satisfying \eqref{eq:qb} with $Q_0=\E X_1^2<\infty$. Put $S_k=\sum_{i=1}^k X_i$, $S_0=0$ and $V_n=\E S_n^2$. Then
\begin{align}
 L(C)nQ_0\le V_n\le U(C)nQ_0,\qquad
 \E\max_{k\le n}|S_k|^2\le K_C nQ_0,\label{eq:finite}\\
 U(C)=(2C-C^{-1})C^4,\qquad
 L(C)=\max\left\{(2/C-C)C^{-4},\frac{C^{-5}}{16C^2+16}\right\}.\nonumber
\end{align}
Both variance constants tend to one as $C\downarrow1$.
\end{theorem}

\begin{proof}
On a length-$n$ path let $M_n=\max_{k\le n}S_k$ and $R_n=M_n-S_n$. The latter is the maximum for the dual path with increments $-X_n,\ldots,-X_1$. Let $\alpha_i,\beta_i$ be the successive increases of these two running maxima, each read from its own starting end. Stationarity and $\E M_k=\E R_k$ at each length give $\E\alpha_i=\E\beta_i=:a_i$. Write
\[
 D_n=\E\sum_{i=1}^n(\alpha_i^2+\beta_i^2),\qquad
 T_n=\sum_{\substack{i,j\ge1\\i+j\le n}}a_i a_j .
\]

\emph{An energy identity.}
Rank the vertices lexicographically by $(S_i,i)$. Let $l_i,r_i$ be the height differences from vertex $i$ to the nearest higher-ranked vertex on its left and right, respectively, setting a missing difference to zero. Thus the left search is strict and the right search weak in height. Pathwise,
\begin{equation}\label{eq:delete}
 \sum_{i=1}^n X_i^2
 =\sum_{i=1}^n(\alpha_i^2+\beta_i^2)+2\sum_{i=0}^n l_i r_i .
\end{equation}
Indeed delete vertices having both neighbors of higher rank on the two sides, in order of increasing rank. At deletion the specified neighbors are adjacent to the vertex. Every intervening vertex had lower rank and was enclosed by two higher ones. The squared edge energy decreases by
$l_i^2+r_i^2-(l_i-r_i)^2=2l_i r_i$. The survivors are the weak records from the left and strict records from the right, meeting at the last maximizer. Their nonzero edge heights from the two ends are exactly the increases of the two maxima. This proves \eqref{eq:delete} including ties.

\emph{Counting heights at a cut.}
Use weak ascending records for the forward walk and strict ones for the dual. Write $A_i,B_j$ for the probabilities of final records in these conventions and $A_0=B_0=1$. Splitting at the last maximum gives
\begin{equation}\label{eq:partition}
 \sum_{i+j=k} A_iB_j\ratio C 1 .
\end{equation}
Indeed the prefix ends at a weak record, and every nonempty prefix sum of the suffix is strictly negative. The latter is the dual final strict record test. Before product comparison the events partition path space.

Write $\widehat S$ for dual sums and define the two first-ascent contributions by
\[
 h_u=\E[S_u\ind_{\{S_u\ge0,\ S_k<0\ (0<k<u)\}}],\quad
 g_v=\E[\widehat S_v\ind_{\{\widehat S_v>0,\ \widehat S_k\le0\ (0<k<v)\}}].
\]
In \eqref{eq:delete} the right search uses the first forward ascent and the left search the first dual ascent, both starting at the cut. For epochs $u,v\ge1$ the possible cuts are $v\le i\le n-u$. The products of the heights with their epoch indicators are nonnegative and use adjacent disjoint words. Thus
\begin{equation}\label{eq:placement}
 nQ_0-D_n\ratio C
 2\sum_{\substack{u,v\ge1\\u+v\le n}}(n-u-v+1)h_u g_v .
\end{equation}
On the other hand, splitting at the preceding record, including time zero, gives
\[
 a_i\ratio C\sum_{p<i} A_p h_{i-p},\qquad
 a_j\ratio C\sum_{q<j} B_q g_{j-q}.
\]
On a path the preceding record and the first ascent on the remaining segment give exactly the final increase. A final weak tie contributes zero. Multiplying the two comparisons and summing over $i+j\le n$, use \eqref{eq:partition} at each $p+q=0,\ldots,n-u-v$. This recovers the placement weight in \eqref{eq:placement} and proves
\begin{equation}\label{eq:energy}
 2T_n\ratio{C^4} nQ_0-D_n .
\end{equation}

\emph{Returning to the terminal value.}
If $\alpha_i\beta_j>0$, every maximum occurs between $i$ and $n-j$. For $i+j\le n$ the two factors depend on disjoint stretches. Also on $\{\alpha_i>0\}$ all subsequent rises are exactly those of the fresh suffix. Thus for $i,j\ge1$ with $i+j\le n$,
\[
 \alpha_i\alpha_{i+j}=\alpha_i(\alpha_j\circ\shift^i),\qquad
 \E[\alpha_i\alpha_{i+j}]\ratio C a_i a_j .
\]
Here $\alpha_j$ on the right is the rise at time $j$ of a walk started at zero. Applying the comparison also in the dual orientation gives
\[
 \E M_nR_n\ratio C T_n,\qquad
 \E(M_n^2+R_n^2)-D_n\ratio C 4T_n .
\]
Since $S_n=M_n-R_n$, the lower and upper bounds on $V_n-D_n$ are $(4/C-2C)T_n$ and $(4C-2/C)T_n$. Equation~\eqref{eq:energy} gives the claimed upper bound and the first lower bound when its coefficient is positive.

For a lower bound at every $C$, comparison with independent centered pieces gives $V_j+V_{n-j}\le CV_n$. After a first crossing of $u>0$ at $j$, the conditional remaining second moment is at most $CV_{n-j}\le C^2V_n$. For $u\ge\sqrt8 C\sqrt{V_n}$ it follows that
$\Prob(M_n\ge u)\le2\Prob(S_n\ge u/2)$. Integrating yields
$\E M_n^2\le(8C^2+8)V_n$, also for the dual and the negative walk. As $\E(M_n^2+R_n^2)\ge C^{-5}nQ_0$ by \eqref{eq:energy}, we obtain the second lower bound and the absolute maximal estimate. When $V_n=0$ the split at one letter already gives $Q_0=0$.
\end{proof}

\subsection{Gaps and the variance rate}

For a stationary law let $C_g$ be the best two-sided comparison constant between finite stretches separated by at least $g$ unused letters. Then $C_g\downarrow1$. This qualitative mixing implication is also Bradley's Theorem 4.1(2) \cite{Bradley}. We recall a proof to specify the uniformity used below.

The shift is ergodic. Approximate an invariant set and its complement by finite windows, separate them by translation and use the lower comparison. Their intersection tends to zero as the approximation improves, forcing a zero marginal. Two independent copies form a source with constant $C^2$, so the paired shift is ergodic too. Let $m_0,M_0$ be the infimum and supremum of adjacent joint-to-product ratios for positive-probability block events. These bounds on rectangles give the same measure inequalities by finite disjoint unions and monotone approximation.

Fix exterior events $U,V$ separated by $g$ sites. Place a fixed adjacent pair of events $A,B$ at all possible positions inside this gap. At each position the probability of all four requirements is between $m_0$ and $M_0$ times the product of the probabilities of the left and right requirements split between $A$ and $B$. Average over positions and divide by $\Prob(U)\Prob(V)$. The joint side is
\[
 \frac{\Prob(U\cap V)}{\Prob(U)\Prob(V)}
 \big(\Prob(A\cap B)+o(1)\big).
\]
Here and below events are translated to the indicated positions. The conditional gap law is bounded by $C^3$ times its ordinary law by two cuts and the marginal lower comparison. Hence the $L^1$ ergodic theorem gives uniform errors in the exterior events. The averaged product side before the factors is $\Prob(A)\Prob(B)+o(1)$ by the paired ergodic theorem, using two independent gap laws conditioned respectively on $U$ and $V$, jointly dominated by $C^2$ times the ordinary pair law. Choose the inner ratio arbitrarily close to $M_0$ for the upper estimate and to $m_0$ for the lower. This proves the assertion.

\begin{proposition}\label{prop:add}
For the sequence in Theorem~\ref{thm:finite}, $V_n/n$ converges to a number $w$. Its interpolated sum process divided by $\sqrt n$ converges to $\sqrt w\,W$. Finite tuples satisfy the joint assertion with the limiting covariance matrix per site.
\end{proposition}
\begin{proof}
Keep $m$ letters and omit $g$ in each of $k$ periods. The row of retained block sums has comparison $C_g$ across any cut of that row, while omitted sums have comparison at most $C$. Write
$\eta(c)=\max\{\sqrt{U(c)}-1,1-\sqrt{L(c)}\}$. The triangle inequality and \eqref{eq:finite} yield
\begin{equation}\label{eq:gap}
 \left|\sqrt{\frac{V_{k(m+g)}}{k(m+g)}}-\sqrt{\frac{V_m}{m+g}}\right|
 \le \eta(C_g)\sqrt{\frac{V_m}{m+g}}
       +\sqrt{\frac{U(C)V_g}{m+g}} .
\end{equation}
At fixed $m,g$ a final incomplete period is negligible as $k\to\infty$. The oscillation is therefore bounded by $K_C\sqrt{Q_0}(\eta(C_g)+\sqrt{g/m})$. Send $g\to\infty$ and $g/m\to0$. The bound is independent of the number of periods. In particular the same argument estimates the distance of $\sqrt{V_m/m}$ to $\sqrt w$ uniformly over one-site transformations with bounded second moment on a common source, by adding $O_C(\sqrt{Q_0}\,g/m)$ for $g\le m$.

For bounded increments, $\E |S_j|^4=O(j^2)$. Indeed choose $H$ so that $C\Prob(\max_{i\le j}|S_i|>H\sqrt j)\le1/2$ for every $j$. Restart at each first absolute crossing of $H\sqrt j$ by the fresh sum. Summing over crossing prefixes and using the upper comparison gives probability at most $2^{-l}$ of $l$ crossings through $j$. The overshoots are bounded by the step bound. This proves the fourth moment assertion.

For fixed $k$ take $k$ nearly equal pieces separated by gaps of length $\lfloor\sqrt n\rfloor$. The gaps cost $o(\sqrt n)$ in $L^2$ and the joint characteristic function factors up to $o(1)$ by the gap comparison. At argument $z/\sqrt n$ each factor is
$1-wz^2/(2k)+O_z(k^{-3/2})+o_n(1)$ by Taylor's formula and the third absolute moment bound. Let $n$ and then $k$ tend to infinity. Removing similar gaps between finitely many macroscopic intervals gives independent Gaussian increments, using scalar projections on each interval and polarization for tuples. The rescaled interpolated fourth moments of increments are bounded by $K|t-u|^2$, first on the grid and then by linear interpolation within cells. This gives tightness. Finally approximate each $L^2$ step by centered bounded truncations. The maximal estimate in \eqref{eq:finite} makes the rescaled path error uniformly small in $L^2$, and the limiting standard deviations converge by the same bound.
\end{proof}

\begin{corollary}[Changing observables]\label{cor:changing}
For each $n$ let $(X_{n,j})_{j\ge1}$ be centered and stationary with common cut bound $C$, common gap bounds $C_g\downarrow1$ and bounded one-site second moments. Put $V_{n,m}=\E(\sum_{j=1}^m X_{n,j})^2$. If $V_{n,m}\to v_m$ for each fixed $m$, then $v_m/m\to v$ for some $v\ge0$ and $V_{n,k_n}/k_n\to v$ whenever $k_n\to\infty$. If also
\[
 \E\big[X_{n,1}^2\ind_{\{|X_{n,1}|>\delta\sqrt n\}}\big]\to0
                       \qquad(\delta>0),
\]
the length-$n$ sum paths on scale $\sqrt n$ converge to $\sqrt v\,W$.
\end{corollary}
\begin{proof}
Apply \eqref{eq:gap} in each row and pass to $n\to\infty$ with $m,g$ fixed. A final incomplete period has bounded $L^2$ norm depending only on $m,g$ and the common bounds. Every cluster point of $\sqrt{V_{n,k_n}/k_n}$ lies within $K(\eta(C_g)+\sqrt{g/m})$ of $\sqrt{v_m/m}$ for $m\ge g$. Such a point exists by boundedness. Taking $g=\lfloor\sqrt m\rfloor$ proves both variance assertions.

By the tail assumption choose $B_n=o(\sqrt n)$ by a diagonal argument so the discarded second moment above $B_n$ tends to zero. Truncate and recenter. The scaled maximal error tends to zero in $L^2$ by \eqref{eq:finite}. For the truncated row the fresh crossing proof gives a fourth moment bound $K(\sqrt l+B_n)^4$ for the absolute maximum over $l$ steps, since the overshoot is at most $2B_n$. On any fixed finite partition into positive-length intervals, the variance limits for the truncated sums are unchanged after division by $n$. The same fixed-$k$ characteristic function proof as in Proposition~\ref{prop:add} applies, since on length $\sim n/k$ the third absolute moment divided by $n^{3/2}$ is $O(k^{-3/2})$ in the limsup. For tightness divide into intervals of $\lceil\delta n\rceil$ steps. The probability that any interval has oscillation above $\epsilon\sqrt n$ is bounded in the limsup by $K\delta/\epsilon^4$ from the maximal fourth moments. Two points at distance at most $\delta$ in rescaled time are covered by at most two consecutive such intervals, giving tightness.
\end{proof}

For instance, on one stationary source satisfying \eqref{eq:qb}, take a one-site event of probability $0<p_n<1$ tending to zero. Use its centered indicator divided by $\sqrt{p_n(1-p_n)}$ as $X_{n,j}$ at site $j$. Every off-diagonal absolute cross moment is at most $C(\E|X_{n,1}|)^2=4Cp_n(1-p_n)$. Thus $v_m=m$. The variance conclusion holds for arbitrarily rare events. The path conclusion applies when $np_n\to\infty$.

\section{Words with random joining errors}\label{sec:words}

For a nonnegative nondecreasing envelope $e$ on $[1,\infty)$ put
\[
 e_*(m)=\sum_{j\ge0}2^{-j/2}e(2^jm).
\]
If $e_*(1)<\infty$, comparison with the dyadic power just above $m$ shows $e_*(m)=o(\sqrt m)$ by a tail of the series. The same argument works on integer arguments.

\begin{theorem}[Joining theorem]\label{thm:join}
Assume stationarity and \eqref{eq:qb}. Let $f_n$ be a real measurable function of the length-$n$ word alone, $f_0=0$, $f_1\in L^2$. Suppose
\[
 \norm{E_{i,j}}_2=\norm{f_{i+j}-f_i-f_j\circ\shift^i}_2\le e(i+j),
 \qquad e_*(1)<\infty .
\]
Put $G_m=f_m-\E f_m$ and let $w_m$ be the limit of
$k^{-1}\Var\sum_{i=0}^{k-1}G_m\circ\shift^{im}$. There are $\lambda\in\R$ and $w\ge0$ with
\begin{align}
 |\E f_m-m\lambda|&\le b_m,\qquad
 L(C)\Var f_m\le w_m\le U(C)\Var f_m,\label{eq:means}\\
 \frac{\Var f_n}{n}&\longrightarrow w,\qquad
 |\sqrt{mw}-\sqrt{w_m}|\le\sqrt{U(C)/2}\,b_m,\label{eq:rate}\\
 \frac{f_n-n\lambda}{\sqrt n}&\Longrightarrow N(0,w),\qquad
 b_m=\sum_{j\ge0}2^{-j/2}\norm{E_{2^jm,2^jm}}_2 .\nonumber
\end{align}
If $w=0$ then $\norm{f_m-m\lambda}_2\le K_C b_m$ for every $m$. For finite tuples on the same source the covariance rates exist and the drift-centered paths have Brownian finite-dimensional limits on scale $\sqrt n$. The full interpolated path limit holds if each coordinate is subadditive, that is, $E_{i,j}\le0$ almost surely at every cut. It also holds for signed scores when each coordinate satisfies $f_1\in L^p$ and
\begin{equation}\label{eq:pdef}
 \norm{E_{i,j}}_p\le K(i+j)^\gamma,\qquad
 p\ge4\ \text{an even integer},\quad 0\le\gamma<1/2-1/p .
\end{equation}
\end{theorem}

\begin{proof}
All scores belong to $L^2$ by induction. Doubling along multiples of $m$ shows that $2^{-j}\E f_{2^jm}$ converges with total displacement from $\E f_m$ at most
$\sum_{j\ge0}2^{-j-1}\norm{E_{2^jm,2^jm}}_2$. Applying the joining estimate to $2^jm$ and $2^jl$ and dividing by $2^j$ shows the limit is additive in $m$, hence $m\lambda$. In particular $b_m\le\sqrt2 e_*(m)$. The per-block assertion in \eqref{eq:means} follows from Theorem~\ref{thm:finite} and Proposition~\ref{prop:add}.

\emph{Complete levels and the remaining intervals.}
Use aligned blocks of length $m$ and denote their centered partial sum through time $k$ by
$P_k^{(m)}=\sum_{i<\lfloor k/m\rfloor,\,i\ge0}G_m\circ\shift^{im}$.
Join adjacent pairs, then pairs of pairs, always starting at the left end. For $l=2^jm$, the row of completed joins consists of $\lfloor n/(2l)\rfloor$ centered errors
\[
 (E_{l,l}-\E E_{l,l})\circ\shift^{2li}.
\]
Its sum has norm at most $\sqrt{U(C)n/(2l)}\norm{E_{l,l}}_2$ by the finite comparison. Its largest absolute partial sum satisfies the same estimate with a constant depending only on $C$. Each row uses its own alphabet. We sum norms over levels, without a comparison between levels.

The unmatched complete pieces have distinct decreasing binary sizes, followed by a remainder shorter than $m$. Merge from the right, so each size $l$ is joined at most once to a word of length less than $l$. Centering contracts the $L^2$ norm. The expense is at most
$O_m(1)+\sum_{2^jm\le n}e(2^{j+1}m)=o(\sqrt n)$ at fixed $m$, by geometric summation and $e(x)=o(\sqrt x)$. Hence
\begin{equation}\label{eq:endapprox}
 \limsup_n n^{-1/2}\norm{G_n-P_n^{(m)}}_2
 \le \sqrt{U(C)/(2m)}\, b_m .
\end{equation}
At fixed $m$, $\norm{P_n^{(m)}}_2/\sqrt n\to\sqrt{w_m/m}$. Thus the limsup and liminf of $\sd(f_n)/\sqrt n$ are finite and differ by at most $\sqrt{2U(C)/m}\,b_m$, which tends to zero with $m\to\infty$. Denote their common value by $\sqrt w$ and return to \eqref{eq:endapprox} at each fixed $m$ to get \eqref{eq:rate}. In particular, when $w=0$, doubling gave a mean error at most $b_m/2$, so
\[
 \norm{f_m-m\lambda}_2^2\le
 \frac{w_m}{L(C)}+\frac{b_m^2}{4}
 \le\left(\frac{U(C)}{2L(C)}+\frac14\right)b_m^2 .
\]
At finitely many times \eqref{eq:endapprox} and Proposition~\ref{prop:add} give the Gaussian limits by bounded Lipschitz tests. For tuples apply the estimates to each projection and polarize. At fixed $m$ the block processes have joint independent increments in the limit, and their covariance matrices per letter converge as $m\to\infty$ by \eqref{eq:rate}.

\emph{Subadditive paths.}
Put $Y_k=f_k-k\lambda$. For every interval $[k,h)\subset[0,n)$ take its maximal complete aligned dyadic unions of $m$-cells and at most two partial end cells. There are at most two maximal unions of each size, since two aligned siblings could be combined. Subadditivity bounds $Y_{h-k}\circ\shift^k$ above by the sum on these pieces. Replacing the complete scores by centered scores costs at most
$2\sum_{2^jm\le n} b_{2^jm}=o(\sqrt n)$ by $b_l=o(\sqrt l)$. Expand the centered scores into leaves and completed joins. At each level the included joins are exactly the aligned parents wholly contained in the interval. They form a consecutive range, so their sum is controlled by twice the maximum absolute partial sum of the row. Partial scores and a possible boundary leaf are bounded by a constant times the largest absolute score of length at most $m$ over all positions, plus $O_m(1)$. This has $L^2$ norm $o(\sqrt n)$ at fixed $m$. Indeed for each such law truncate its square at $\epsilon n$ and sum the excess expectations over $O(n)$ positions before letting $\epsilon\downarrow0$.

Consequently a single nonnegative random variable $U_{n,m}$ works for all intervals in
\[
 Y_{h-k}\circ\shift^k\le P_h^{(m)}-P_k^{(m)}+U_{n,m},
 \qquad
 \limsup_n n^{-1/2}\norm{U_{n,m}}_2\le K_C b_m/\sqrt m .
\]
A prefix gives the upper bound. For the lower bound use $Y_k\ge Y_n-Y_{n-k}\circ\shift^k$ on the complementary interval. Thus
\[
 \max_{k\le n}|Y_k-P_k^{(m)}|
 \le U_{n,m}+|G_n-P_n^{(m)}|+b_n .
\]
Divide by $\sqrt n$, apply \eqref{eq:endapprox} and then let $m\to\infty$. Interpolating the block step functions costs $o(\sqrt n)$ in $L^2$ at fixed $m$ by the same square truncation. The argument works coordinate by coordinate before taking signed linear combinations.

\emph{Signed paths.}
Under \eqref{eq:pdef} we claim $\norm{Y_j}_d\le K_d\sqrt j$ for every even $2\le d\le p$. Order two follows from \eqref{eq:means}--\eqref{eq:rate}. Split a length $n\ge2$ into nearest halves $i,j$. In the fourth moment of $Y_i+Y_j\circ\shift^i$, the two pure terms under the inductive bound $A\sqrt k$ for $k<n$ contribute at most $(5/9)A^4n^2$, since $(i^2+j^2)/n^2\le5/9$. For mixed terms use the upper comparison on absolute products and
\[
 \E|Y_k|^3\le\norm{Y_k}_2\norm{Y_k}_4^2 .
\]
Their sum is at most $K(1+A^2)n^2$. Taking fourth roots and adding $Kn^\gamma$ for the join closes the induction for large $A$. For even $d\ge6$ the pure coefficient is still at most $5/9$. Only order $d-1$ in the mixed terms requires the current inductive bound. Cauchy--Schwarz gives
$\E|Y_k|^{d-1}\le(\E|Y_k|^{d-2}\E|Y_k|^d)^{1/2}$, so the mixed sum is $O_d((1+A^{d/2})n^{d/2})$. The same argument closes each order.

On a horizon $2^h$ the maximum increment at dyadic mesh $2^{-j}$ in rescaled time has unscaled $L^p$ norm at most
$K2^{j/p}(2^{(h-j)/2}+2^{h\gamma})$, by splitting at each left endpoint. Sum these norms divided by $2^{h/2}$ for $J\le j\le h$. The result is at most
\[
 K\big(2^{-J(1/2-1/p)}+2^{-h(1/2-\gamma-1/p)}\big).
\]
Approximating each endpoint by its nested dyadic left endpoints bounds the modulus at mesh $2^{-J}$ by twice this sum in norm, up to an absolute factor for interpolation. Enlarging a horizon to the next power of two costs a bounded factor. This gives tightness.
\end{proof}

The path qualification matters. For independent uniform $[0,1]$ letters $X_k$ take $f_k=\sqrt k\,\ind_{\{X_k\le1/k\}}$. All defect norms are at most three in $L^2$ and the variance rate is zero. Yet the probability of no spike in the last half of $n$ sites is $\prod_{k=\lfloor n/2\rfloor+1}^n(1-1/k)=\lfloor n/2\rfloor/n$. 

\begin{remark}[How much lower comparison is needed?]
For a centered step $X_1$ a shorter argument yields $V_n\ge c_C n(\E|X_1|)^2$. Indeed let $A,B$ be the sums of the forward and dual record probabilities in \eqref{eq:partition} from zero through $n-1$. Then $AB\ge n/C$ by summing that partition. At a record the entire positive part of the next step contributes to the next rise. Lower comparison in both orientations gives
$\E M_n=\E R_n\ge\max(A,B)\E|X_1|/(2C)$. Use the first-crossing estimate $\E M_n^2\le(8C^2+8)V_n$.
This weaker inequality combined with \eqref{eq:endapprox} at $w=0$ gives $\norm{G_m}_1\le K_C b_m$, already enough for the tightness used in \secnum{sec:kernel} when the errors are bounded in $L^2$. The loss relative to one-site variance for a centered indicator is a factor $4p(1-p)$. The sharper comparison gives \eqref{eq:intro} directly for every summable envelope and the calibration used in Corollary~\ref{cor:changing}.
\end{remark}

\subsection{Exponential moments and a change of law}

\begin{lemma}\label{lem:expo}
Under the assumptions of Theorem~\ref{thm:join}, suppose $|f_n|\le Kn$ and, enlarging the summable envelope if needed,
\begin{equation}\label{eq:expdef}
 \Prob\{|E_{i,j}|>e(i+j)+x\}\le K e^{-cx}\qquad (x\ge0).
\end{equation}
Then the path limit holds and for every $z>0$,
\begin{equation}\label{eq:allz}
 \sup_{n\ge1}\E\exp\left(\frac z{\sqrt n}\max_{k\le n}|f_k-k\lambda|\right)<\infty .
\end{equation}
The limit and bound persist under any law with bounded density relative to this stationary law.
\end{lemma}
\begin{proof}
Over all subwords and cuts up to $n$, the largest positive excess over the corresponding threshold has tail at most $K(n+1)^3e^{-cx}$. Its norm in every fixed finite $L^p$ is $O_p(\log(n+2))$. Thus in the signed prefix expansion the unmatched joins cost uniformly in $L^2$ at most
\[
 O_m(1)+O(\log^2(n+2))+K\sum_{2^jm\le n} e(2^{j+1}m)=o(\sqrt n)
\]
at fixed $m$, including their centering. Apply the maximal row bound and $\max_{k\le n}|\E f_k-k\lambda|\le\sqrt2 e_*(n)$. This proves the path approximation as above and, taking $m=1$, $\E M_n^2=O(n)$ for $M_n=\max_{k\le n}|Y_k|$.

Choose $H$ with $C\Prob(M_n>H\sqrt n)\le1/2$ for all $n$. Restart the score after each first absolute crossing by the fresh drift-centered score. The probability of at least $l$ completions is at most $2^{-l}$ by summing over stopped prefixes. Outside a set of probability $O(e^{-c'\sqrt n})$ every join is bounded by $K'\sqrt n$. There a completed piece costs at most $H\sqrt n+K'\sqrt n+O(1)$ by splitting off its last letter. Rejoining the completed pieces and one unfinished piece bounds $M_n/\sqrt n$ by a constant times one plus the number of completions. On the exceptional set use $M_n\le K''n$. This proves \eqref{eq:allz} for some $z_0>0$.

For general $z$ choose a fixed $l$ so that $2z\sqrt{\lceil n/l\rceil/n}\le z_0$ eventually. Bound $M_n$ by the sum of the maxima on $l$ nearly equal pieces plus $l$ times the largest absolute join. Apply Cauchy--Schwarz. For the piece product use \eqref{eq:qb} at cost $C^{l-1}$ and the $z_0$ bound. For the joins integrate the excess tail above $e(n)+O(\log(n+2))$ at parameter $2zl/\sqrt n$, which is eventually below $c/2$. The remaining bounded horizons cause no problem.

Finally a one-letter shift changes the scaled path by $o(1)$ in uniform $L^2$, by splitting $f_{k+1}$ at its first and last letters and using the maximum excess estimate. For a bounded Lipschitz path test subtract its stationary expectation. The resulting variables are asymptotically shift invariant in $L^2$. Every weak subsequential limit is shift invariant, by bounded linearity of the shift on $L^2$, and is centered, hence zero by ergodicity. Pairing with the bounded density transfers weak convergence. Domination transfers \eqref{eq:allz} and uniform integrability.
\end{proof}

\section{Observations on a variable clock}\label{sec:stops}

Work on the finite effective alphabet of Theorem~\ref{thm:balls}, for now without maps. By \eqref{eq:qb} every word $w$ of length $n$ has initial cylinder probability $\mu[w]\ge e^{-Kn}$. Set $L_n=\sum_{j=1}^n L(x_j)$, $\tau_t=\min\{n\ge0:L_n\ge t\}$ and $S_t=\shift^{\tau_t}$. An observation $O_t$ is a deterministic function of the stopped word, jointly measurable in path and time in a standard Borel space and constant at zero. Write
\[
 p_t=\operatorname{law}_\mu(O_t),\qquad
 I_t=-\log p_t(O_t),\qquad N_t=\#\operatorname{supp}p_t ,
\]
where support here means the finite set of attained values. Then $0\le I_t\le K(1+t)$. In the actual incidence relation
\begin{equation}\label{eq:incidence}
 (O_r,O_t\circ S_r)\ \longleftrightarrow\ O_{r+t}
\end{equation}
join two values if they occur on a common path. Assume both degrees are at most $M(r+t)$, with $M\ge1$ nondecreasing and locally bounded. Put
\begin{equation}\label{eq:degree}
 d(t)=1+\log M(t),\qquad d_*(t)=\sum_{j\ge0}2^{-j/2}d(2^jt),
 \qquad d_*(1)<\infty .
\end{equation}

\begin{proposition}\label{prop:clock}
Under \eqref{eq:qb}, \eqref{eq:incidence} and \eqref{eq:degree} there are $D,v\ge0$ with
\[
 \lim_{t\to\infty}\frac{\E I_t}{t}=D,\qquad
 \lim_{t\to\infty}\frac{\Var I_t}{t}
 =\lim_{t\to\infty}\frac{\E(I_t-Dt)^2}{t}=v .
\]
The real-time endpoint $(I_t-Dt)/\sqrt t$ tends to $N(0,v)$ with convergence of all fixed real exponential moments. The integer interpolants on time scale $T$ with space scale $\sqrt T$ tend to $\sqrt v\,W$ after centering at $Dt$. Uniformly for $t\ge1$,
\begin{equation}\label{eq:oneblock}
 c\sqrt{vt}-K d_*(t)\le\sd(I_t)\le\norm{I_t-Dt}_2
        \le K\big(\sqrt{vt}+d_*(t)\big).
\end{equation}
\end{proposition}

\subsection{Deterministic comparisons}
For two coupled discrete variables with masses $a_y,b_x$ and joint weights $w_{yx}$, each conditional information $\log(a_y/w_{yx})$ or $\log(b_x/w_{yx})$ exceeds $\log M+z$ with probability at most $e^{-z}$ if both degrees are at most $M$. Sum the small conditional masses in each row or column. Their difference is the log mass ratio. In \eqref{eq:incidence} the pair marginal lies within factors $C^{\pm1}$ of $p_r\otimes p_t$, by summing over two prefix-free word families. In particular all pairs occur. Thus
\begin{equation}\label{eq:obsdef}
 \Delta_{r,t}=I_{r+t}-I_r-I_t\circ S_r,\qquad
 \mu\{|\Delta_{r,t}|>\log C+\log M(r+t)+z\}\le2e^{-z}.
\end{equation}
For times differing by at most $H$, splitting at the earlier one gives the same tail for the information difference with an extra $K(1+H)$ in the threshold. These estimates are unconditional.

Any finite-alphabet law $\rho$ satisfying \eqref{eq:qb} admits a comparable stationary law $\bar\rho$. Indeed all translates are between $C^{-1}\rho$ and $C\rho$ on cylinders by summing the comparison. A weak subsequential limit of Ces\`aro averages is invariant with the same bounds, hence satisfies \eqref{eq:qb} with constant at most $C^4$. We apply this observation after parsing the code, retaining the original masses in the definition of the scores.

\subsection{One parsing for each duration}
\begin{proof}[Proof of Proposition~\ref{prop:clock}]
Fix $t\ge1$ and repeatedly read a fresh stopped \emph{word} of duration $t$. Its alphabet is finite and prefix-free. The parsed law $\rho_t$ satisfies \eqref{eq:qb} with the same $C$ since a parsed cylinder specifies exactly one concatenation. Take a stationary version $\bar\rho_t$ as above. Let $\Lambda_n$ be the actual cost of the first $n$ blocks, between $nt$ and $n(t+b)$. Choose $0<\delta<a$ and set $g(x)=\delta\lfloor x/\delta\rfloor$. Use the word score
\[
                         F_n=I_{g(\Lambda_n)} .
\]
The last letter costs at least $a$, so the selected stop ends exactly at the last letter of the $n$th word. In particular the score is a function of that prefix alone and $|F_n|\le K_t n$ for $n\ge1$.

For a split $i+j=n$ denote the rounded costs of the first part, the second part and the full word by $r,u,z$, respectively. The shift by $i$ parsed words agrees pathwise with $S_r$ because $r>\Lambda_i-a$ for $i\ge1$. Then $z-r-u\in\{0,\delta\}$ and the joining error equals
\[
                    \Delta_{r,u}+I_z-I_{r+u}.
\]
Before making this selection, the first two costs have at most $2+ib/\delta$ and $2+jb/\delta$ possibilities. The widths of these bands are independent of $t$. Apply \eqref{eq:obsdef} and its short-time consequence at \emph{every} candidate triple under the original law, sum the probabilities and then use domination by $C$ for the stationary parsed law. In particular the probability of a defect larger in absolute value than $K d(n(t+b)+2\delta)+2x$ is at most $K(1+n)^2 e^{-x}$ for $x\ge0$. Absorbing the polynomial gives \eqref{eq:expdef} and the $L^2$ estimate with
\begin{equation}\label{eq:parse}
 e_t(n)=K_1\big(\log(2+n)+d(n(t+b)+2\delta)\big),\qquad
 (e_t)_*(1)\le K_2d_*(t).
\end{equation}
The last inequality follows by a fixed shift of the dyadic index, since $t\ge1$. Both constants are independent of $t$.

Let $\ell_t=\E_{\bar\rho_t}\Lambda_1$, let $\lambda_t$ be the drift of $F_n$ and put
\[
 D_t=\lambda_t/\ell_t,\qquad X_n=F_n-D_t\Lambda_n .
\]
Subtracting the clock on the same path preserves all joining errors and gives zero drift. Denote the variance rate of $X_n$ by $w(t)$. By Lemma~\ref{lem:expo} its path limit and exponential bounds hold under $\rho_t$. For $k(r)=\min\{n:\Lambda_n\ge r\}$,
\[
 \sup_{0\le u\le1}|k(Tu)/T-u/\ell_t|\longrightarrow0
 \quad\text{almost surely}.
\]
The ergodic theorem for $\bar\rho_t$ transfers by equivalence. Inversion gives convergence at fixed $u$ since the overshoot is bounded, then uniformly by monotonicity. The clock limit is deterministic. Hence the clock and the interpolants of $X$ converge jointly, even though both use the same letters. Evaluating the latter at the former gives the limit $\sqrt{w(t)}\,W(u/\ell_t)$ for $X_{k(Tu)}/\sqrt T$ by continuity of Brownian paths. The bound $k(T)\le\lceil T/t\rceil$ transfers all fixed scaled exponential bounds for the maximum.

At each deterministic $r$ the selected grid point $g(\Lambda_{k(r)})$ is in $[r-\delta,r+t+b]\cap[0,\infty)$, a list of $O_t(1)$ possibilities on the grid. Using the short-time estimate before selection gives
\[
 \mu\{|I_r-D_t r-X_{k(r)}|>K_t(1+d(r+t+b))+x\}\le K_t e^{-c_t x}.
\]
The threshold is $o(\sqrt r)$ for fixed $t$. At the integer times up to $T$ a union bound adds $O_t(\log(2+T))$, still $o(\sqrt T)$. This proves the interpolated limit. At a real endpoint the exponential moments of the scaled absolute error tend to one by tail integration. H\"older's inequality and \eqref{eq:allz} give uniform integrability of all fixed exponential tests and the first two moments. In particular, for every fixed parsing,
\begin{equation}\label{eq:clock}
 D_t=\lim_{r\to\infty}\E I_r/r=D,\qquad
 w(t)/\ell_t=\lim_{r\to\infty}\Var(I_r)/r=v .
\end{equation}
Thus the two coefficients are independent of the parsing.

We can now use \eqref{eq:means}--\eqref{eq:rate} at block size one for $X$ under each $\bar\rho_t$. The one-block mean has magnitude at most $K d_*(t)$, and the standard deviation lies between $c\sqrt{\ell_t v}-K d_*(t)$ and $K(\sqrt{\ell_t v}+d_*(t))$. The comparison of laws transfers norms and standard deviations up to fixed factors, using the infimum over constants for the latter. The first rounded cost is within $b+\delta$ of $t$ with a uniformly bounded list of choices. Returning to $I_t$ costs $O(d_*(t))$ in $L^2$ by \eqref{eq:obsdef}, and the clock correction differs from $Dt$ by $O(1)$. Since $t\le\ell_t\le t+b$, this proves \eqref{eq:oneblock}.
\end{proof}

\section{Pressure and the zero-variance branch}\label{sec:pressure}

With only positive atoms counted, set $F_t(q)=\log\sum_x p_t(x)^q$ for $q\ge0$. In particular $F_t(0)=\log N_t$.

\begin{theorem}\label{thm:pressure}
Under the assumptions of Proposition~\ref{prop:clock}, $P(q)=\lim_{t\to\infty}F_t(q)/t$ exists for $q\ge0$, is convex, and satisfies
\begin{equation}\label{eq:expansion}
 0\le D=-P'(1)\le s=P(0),\qquad
 P(1-h)=Dh+\tfrac12 vh^2+o(h^2).
\end{equation}
Equality $D=s$ implies $v=0$. If $M(t)\le K(2+t)^\kappa$ then $P$ is continuously differentiable for $|q-1|<1/(16(1+\kappa))$ and $P''(1)=v$ classically. If $\log M(t)=o(\log(2+t))$, then $P\in C^1(0,\infty)$ and $v=0$ implies $D=s$.
\end{theorem}

\subsection{Finite volumes and curvature}
Refine each of the two marginals in \eqref{eq:incidence} to their common edge law. Splitting an atom among at most $M$ edges changes the log power sum by a number between $0$ and $(1-q)\log M$, with the endpoints taken in either order. This follows from convexity or concavity of the power and at zero by counting. Both changes have the same sign. Comparison of the pair with the product therefore gives
\[
 |F_{r+t}(q)-F_r(q)-F_t(q)|
 \le q\log C+|1-q|\log M(r+t).
\]
As in the doubling proof of \eqref{eq:means}, $2^{-j}F_{2^jt}(q)$ has an additive limit in $t$. It is locally bounded by the linear information and count bounds, hence equals $tP(q)$. Summing the errors yields
\begin{equation}\label{eq:fv}
 |F_t(q)-tP(q)|\le q\log C+|1-q|\sum_{j\ge1}2^{-j}\log M(2^jt).
\end{equation}
The sum is $o(\sqrt t)$ by \eqref{eq:degree}. This proves convergence for all real times and convexity by passage to the limit.

Let $\chi(h)=P(1-h)-Dh$. For fixed real $z$ and positive integer $k$, use \eqref{eq:fv} at duration $kt$ and order $1-z/\sqrt t$. Then
\[
 \left|t\chi(z/\sqrt t)-\frac1k\log\E
   \exp\left(\frac{z(I_{kt}-Dkt)}{\sqrt t}\right)\right|
 \le\frac{\log C+o(1)}k .
\]
The logarithm divided by $k$ tends to $vz^2/2$ by Proposition~\ref{prop:clock}. Send $t\to\infty$ first and $k\to\infty$ second. Taking $z=\pm1$ and $t=h^{-2}$ gives \eqref{eq:expansion}. Using a single volume without this second limit would leave a constant error. Entropy is bounded by $\log N_t$, so $D\le s$. At equality,
\[
 \mu\{I_t>Dt+\epsilon\sqrt t\}\le N_t e^{-Dt-\epsilon\sqrt t}\to0
\]
by \eqref{eq:fv} at zero. The Gaussian limit forces $v=0$.

A quadratic expansion at one point does not itself give differentiability on a neighborhood. In \app{app:tilt} we prove the required neighborhood for polynomial degrees and differentiability at every positive order for subpolynomial degrees. A convex function differentiable on an open interval has continuous derivative there. Squeezing $\chi'(h)$ between the two secants of length $\epsilon|h|$ at $h$ gives
\[
 |\chi'(h)-vh|\le v\epsilon|h|/2+o_\epsilon(|h|).
\]
Letting $\epsilon\downarrow0$ proves classical curvature.

\subsection{Inserting an observation}\label{sec:insert}
Suppose $v=0$ and $\log M(t)=o(\log(2+t))$. Then $d_*(t)=o(\log(2+t))$ by summation against geometric weights. Replace the initial letter law by its comparable stationary version, using its own observation masses in this subsection. All log masses change by $O(1)$ and all $L^2$ norms are comparable. Thus for $Z_r=I_r-Dr$, \eqref{eq:oneblock} gives
\[
                   \sup_{r\le N}\norm{Z_r}_2\le K d_*(N)
                   \qquad(N\ge1).
\]
We keep $C$ for the new cut constant.

Fix a middle duration $m$ and total duration $N>m$. For $0\le l\le N-m$ read three fresh words of durations $l,m,r=N-m-l$ with observations $U,X,V$ and write $Y=O_N$. For an attained middle value $x$ define
\[
 A_l(x)=\sum_{u,v}\sum_{y:\,(u,x,v)\ \mathrm{incident\ to}\ y}p_N(y).
\]
Each fixed $y$ is incident to at most $M(N)^2$ triples. Indeed first split at $l$ with remaining duration $m+r$, then split that fresh tail at $m$. Consequently $\sum_x A_l(x)\le M(N)^2$. The triple law lies within factors $C^{\pm2}$ of the product. Given $X=x$ the exterior law is dominated by $C^4p_l\otimes p_r$, and
\[
 \E\left[\frac{p_N(Y)}{p_l(U)p_r(V)}\,\middle|\,X=x\right]\le C^4 A_l(x).
\]
Apply Jensen's inequality to the negative logarithm and bound the exterior centered expectations by domination. We obtain
\begin{equation}\label{eq:insert}
 \E[Z_N\mid X=x]\ge -Dm-\log A_l(x)-K d_*(N).
\end{equation}
This argument avoids conditioning an unconditional joining tail on a rare value.

Write $p=p_m(x)$, $w_l=\Prob(X=x)\ratio{C^2}p$ and put
\[
 B_N=\frac1{N-m}\int_0^{N-m}\ind_{\{O_m\circ S_l=x\}}\,dl,\qquad
 c_x=\frac{\E[L(x_1)\ind_{\{O_m\circ\shift=x\}}]}{\E L(x_1)} .
\]
All integrands here and in the count are measurable by finite word enumeration on bounded time intervals. Stationarity gives $c_x\ratio{b/a}p$. The centered variable $H_x=L(x_1)(\ind_{\{O_m\circ\shift=x\}}-c_x)$ uses at most $h=1+\lceil m/a\rceil$ letters and has second moment $O(p)$. Since $S_l=\shift^j$ on $(L_{j-1},L_j]$, completing the last interval gives
\[
 \left|(N-m)(B_N-c_x)-\sum_{j=1}^{\tau_{N-m}}H_x\circ\shift^{j-1}\right|\le b.
\]
Split the sum into $h$ residue classes, each using disjoint windows. Its random endpoint is bounded by $1+N/a$. Apply the maximal bound of \eqref{eq:finite} on each class at the deterministic cap and add norms. For $N\ge 2(1+m)$ this yields
\[
                \norm{B_N-c_x}_2\le K\big(\sqrt{hp/N}+1/N\big).
\]
Since $p\ge e^{-K_0(1+m)}$, choose $N=\exp((K_0+2)(1+m))$. Then $\norm{B_N-c_x}_2/p\to0$ uniformly in $x$.

Let $\omega_x$ be the probability measure proportional to $w_l\,dl$ on $[0,N-m]$. Since $\norm{B_N}_2=O(p)$ and $\E B_N\ge C^{-2}p$, the average of the left side of \eqref{eq:insert} under $\omega_x$ is $\E[Z_N B_N]/\E B_N\le Kd_*(N)$ by Cauchy--Schwarz. Thus
\[
 \log\int A_l(x)\,d\omega_x(l)
 \ \ge\int\log A_l(x)\,d\omega_x(l)\ge -Dm-Kd_*(N).
\]
The density of $\omega_x$ relative to the uniform law is at most $C^4$ for every $x$. Pass to the uniform averages before summing over $x$ to obtain
\[
                \log N_m\le Dm+O(d_*(N)+d(N))=Dm+o(m).
\]
Thus $s\le D$, proving the reverse implication. Together with \app{app:tilt} this completes Theorem~\ref{thm:pressure}. At polynomial degrees the last cost can be of order $m$. An example in \app{app:lil} shows the distinction is real for general observations.

\section{From merged maps to balls}\label{sec:geometry}

Return to the similarities of \secnum{sec:intro}. Write $\mathcal G$ for the generated monoid including the identity. For a transformation $g$, let $L(g)$ be minus the logarithm of its contraction ratio. Take $O_t$ to be the stopped map. Define
\[
 R(x)=\sup_{g\in\mathcal G}\#\{u\in\cW_x:g=uv,\ v\in\mathcal G\},
 \qquad M(t)=K_0\sup_{0\le x\le t}R(x)
\]
for a sufficiently large fixed $K_0$. To pass from stopped transformations to the mass of a ball we will use \eqref{eq:degree} for this $M$, and separately
\begin{equation}\label{eq:spatial}
                    \log P_A(t)=o(\sqrt t)\qquad(A>0\text{ fixed}).
\end{equation}
Under bounded packing both conditions hold with bounded $M$, since any point of $gK$ belongs to every such $uK$.

\begin{proposition}\label{prop:geo}
With \eqref{eq:degree} and \eqref{eq:spatial}, the rates, endpoint exponential moments and interpolated limits of Proposition~\ref{prop:clock} hold also for $J_t$ and for the information of the sampled mesh cube. The pressure in Theorem~\ref{thm:pressure} agrees at positive orders with the mesh pressure and the ball integral pressure. One has $s=\dimH K$ and $\nu$ has exact dimension $D$. All applicable differentiability and sign assertions of Theorem~\ref{thm:pressure} hold with the indicated $M$. In the upper bound of \eqref{eq:oneblock} for $J_t$ one adds $C_1(1+\log P_A(t+c_1))$ for fixed $C_1,A,c_1$.
\end{proposition}

\begin{proof}
Let $U,V$ be the maps of two successive fresh stops of durations $r,t$, and $Y$ the actual terminal map. Then $UV=YQ$ with $Q$ a suffix of cost at most $2b$, hence from a fixed finite list. Given $U,V,Q$, right cancellation determines $Y$. Given $Y,Q$ there are at most $R(r)$ possibilities for $U$, and left cancellation determines $V$. This proves \eqref{eq:incidence}. Also the information difference between two map stops at bounded time distance has a uniform exponential tail above a constant. Indeed the later word extends the earlier by a suffix of bounded cost, and given this suffix either map determines the other. Apply the conditional information estimate of \secnum{sec:stops} directly.

Choose $c_0>\max(1,\diam K)$ and set $y=t+\log c_0$. The sampled map $W_y$ has $W_yK\subset B(Z,e^{-t})$. Two maps at $y$ whose images have distance at most $c_0e^{-y}$ are neighbors in a symmetric relation of degree at most $P_A(y)$ for any fixed $A>c_0+\diam K$. The ball mass is bounded above by the sum of the neighbor masses of $W_y$. Therefore
\[
 \frac{\nu(B(Z,e^{-t}))}{p_y(W_y)}\ge1,\qquad
 \E\frac{\nu(B(Z,e^{-t}))}{p_y(W_y)}\le P_A(y).
\]
The expectation bound follows by summing over the sampled map and reversing the neighbor sum. Markov's inequality and the bounded-time map comparison give a uniform exponential excess tail for $|J_t-I_t|$ above $C_1(1+\log P_A(y))$. A map image meets a bounded number of mesh cells at time $t$ by diameter, and a cell meets at most $P_{A'}(t)$ images for fixed $A'$ large enough. Thus the sampled mesh information has the corresponding comparison by the two marginal degrees. Under \eqref{eq:spatial} all these errors divided by $\sqrt t$ go to zero in every finite $L^p$, with absolute exponential moments tending to one at each fixed scaled parameter.

At integers through $T$ the maximum error divided by $\sqrt T$ tends to zero in probability by a union bound, since the largest threshold is $o(\sqrt T)$. This proves the asserted path transfers. For open balls $J_t$ is right-continuous by continuity of mass from below, so suprema on a compact interval can be taken over a countable dense set and the right endpoint. Monotonicity sandwiches $J_t$ between adjacent integer values, so tightness of the interpolated moduli gives the actual real-time assertion of Theorem~\ref{thm:balls}. In particular this assertion needs no regularity of a general family $O_t$ between integers. Fourth moments at integer endpoints and Borel--Cantelli give $J_n/n\to D$ almost surely, hence the same at all real times. This is exact dimensionality. For the lower dimension bound restrict to positive-mass subsets with uniform eventual upper ball bound $r^{D-\epsilon}$ and use covers centered there. For the upper bound exhaust a full set by subsets with uniform eventual lower bound $r^{D+\epsilon}$. Disjoint equal-radius balls centered on each subset number at most $r^{-D-\epsilon}$ and maximal such families cover after tripling radii. Let $\epsilon\downarrow0$.

Covering by $N_t$ images of diameter $O(e^{-t})$ gives $\dimH K\le s$. For $0<\beta<s$ choose $T\to\infty$ with $N_Te^{-\beta T}$ at least half its running supremum, possible since it tends to infinity. Choose one representation per stopped map at $T$ and distribute mass $1/N_T$ on one point of each image, retaining multiplicities. At fixed $r<T-b$, each chosen prefix map $u$ at duration $r$ has at most $N_{T-L(u)}$ descendants, since their remaining words stop at exactly that residual duration. Their proportion is at most $2e^{-\beta L(u)}$. Each open ball of radius $e^{-r}$ therefore has mass at most $2P_1(r)e^{-\beta r}$. Pass to a weak subsequential limit on $K$ using the open-set inequality. Condition~\eqref{eq:spatial} gives the mass bound at every exponent below $\beta$, hence $\dimH K\ge\beta$. This proves equality also when $s=0$ by the upper bound.

The mesh comparison by edge refinement changes the log power sum by $o(t)$ at fixed $q>0$. For the ball integral use a finer mesh of side $e^{-t}/c$ with $c>\sqrt d$. If the sampled cell has mass $p_i$, the ball contains it and has mass at most $h_i$, the sum over a symmetric bounded number of neighboring cells. Thus $\sum_i h_i^q\le C_q\sum_i p_i^q$. For $q>1$ apply H\"older to $\sum_i p_i h_i^{q-1}$ for the upper bound on the integral and use containment for the lower bound. For $0<q<1$ containment gives the upper bound, and the lower follows from
\[
 \sum_i p_i^q=\sum_i (p_i h_i^{q-1})^q(h_i^q)^{1-q}
 \le\left(\sum_i p_i h_i^{q-1}\right)^q\left(\sum_i h_i^q\right)^{1-q}.
\]
Only occupied cells enter. The fixed change of mesh scale leaves the rate unchanged. Hence $t^{-1}\log\E e^{(1-q)J_t}\to P(q)$, including the trivial case $q=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:balls}]
Bounded packing gives bounded incidence and bounded transfer error in $L^2$. Apply Propositions~\ref{prop:clock} and \ref{prop:geo} and Theorem~\ref{thm:pressure}. When $v=0$, \eqref{eq:oneblock} gives the uniform bound, whose converse follows by division by $t$. The iterated logarithm assertion follows from \app{app:lil}.
\end{proof}

\begin{example}[Unbounded errors with bounded packing]\label{ex:markov}
We use the interval system of \cite[Section 10.2]{GA}. On the line take $\phi_i(x)=x/2+i/4$ for $i=0,1,2$ and $\phi_3(x)=x/4$. Give a stationary Markov chain diagonal transition entries $(.90,.99,.90,.90)$ and equal off-diagonal entries within each row. The invariant vector is $\pi=(1,10,1,1)/13$ by balance. All transitions are positive, so the cut ratio is $P_{ij}/\pi_j$ at a boundary $ij$. The attractor is $[0,1]$. Translations at ratio $2^{-k}$ lie in $2^{-k-1}\mathbb Z$ by composition, and at most two exponents occur at a stop. Thus packing is bounded. The maps satisfy $02=10$ and $3=00$. The largest row entropy is $-.9\log .9-.1\log(.1/3)<\log2$. By the ergodic theorem the negative log mass per letter of a typical cylinder tends to at most this value. Its image lies in the ball of radius $2^{1-n}$ about the coded point at length $n$, so $D<1$.

At durations $\log2,m\log2$, follow the word $1\,0^m$ with $m\ge2$. The same terminal map has spelling $0\,1^{m-1}2$. The first map has mass $\pi_1$. The second has zero translation and requires at least $\lceil m/2\rceil$ initial letters in $\{0,3\}$, with probability of remaining there at each step $14/15$. The last transition of the alternative spelling has probability $P_{12}=1/300$. Thus the terminal mass divided by the product of the two fresh map masses is at least
\[
 \frac{\pi_0(1/30)(.99)^{m-2}(1/300)}
      {\pi_1(14/15)^{\lceil m/2\rceil-1}} .
\]
This diverges since $.99^2>14/15$. The joining errors are unbounded on positive-probability words.
\end{example}

\section{Matrix losses and limiting subspaces}\label{sec:planes}

We retain the stationary joint matrix law and strong irreducibility of \secnum{sec:intro}. Until moments are explicitly assumed, no integrability is required. All finite words on $\cS$ are supported, by iterating the lower comparison for each fixed length. In a single coordinate abbreviate the random product by $B_n$, its singular values by $s_1(B_n)\ge\cdots\ge s_d(B_n)$, and use $G^*$ for transpose. For products $U,V$ in chronological order and a unit vector $v$ put
\begin{align*}
 N(G)&=\log(\norm G\norm{G^{-1}}),\qquad p(t)=\Prob\{N(A)>t\},\\
 D_G(v)&=\log\frac{\norm G}{\norm{Gv}},\qquad
 \Delta(U,V)=\log\frac{\norm U\norm V}{\norm{VU}} .
\end{align*}
All three quantities are nonnegative. A cut at lengths $k,m$ has loss $\Delta_{k,m}$ computed from the two adjacent products. All empty products are identities. Matrix estimate constants may depend on the law and representation.

\begin{theorem}[Corrected scores]\label{thm:corrected}
Let $h_i$ be continuous real functions on the joint support. Define
\[
 f_i(w)=F_i(w)-\sum_{x\ {\rm in}\ w}h_i(x),\qquad
 \ell_i(w)=L_i(w)-\sum_{x\ {\rm in}\ w}h_i(x),
\]
where the sums count occurrences. Assume in each coordinate
\begin{equation}\label{eq:matmom}
 F_i(x_1)-h_i(x_1)\in L^2,\qquad \sup_{k,m}\E\Delta_{k,m}^2<\infty .
\end{equation}
There are a vector $\lambda_f$ and a positive semidefinite matrix $Q_f$ with
\[
 \E f_n=n\lambda_f+O(1),\qquad n^{-1}\Cov(f_n)\to Q_f,\qquad
 \frac{f_{\lfloor nt\rfloor}-\lfloor nt\rfloor\lambda_f}{\sqrt n}
      \Longrightarrow Q_f^{1/2}W(t).
\]
The kernel is given by
\begin{align}
 \theta\in\ker Q_f
 &\ \Longleftrightarrow\ \sup_{w\in\cS^*}
       |\theta\cdot(f(w)-|w|\lambda_f)|<\infty \label{eq:kernel}\\
 &\ \Longleftrightarrow\ \exists\,d_\theta\quad
       \theta\cdot\ell(w)=d_\theta |w|\quad(w\in\cS^*),\nonumber
\end{align}
with $d_\theta=\theta\cdot\lambda_f$. The same weak limit holds jointly for the corrected log spectral radii $\ell_i$ and log stretches at fixed inputs with the same additive corrections. When $\E N(A^i)^2<\infty$ these replacements also have bounded mean errors and the same covariance rates in the corresponding coordinates.
\end{theorem}

The choice $h_i(x)=F_i(x)$ gives the signed total cancellation $F_i(w)-\sum F_i(x)$ with zero one-letter score. It is defined word by word even where the two expectations separately would be infinite. We give an exact geometric test for the second hypothesis of \eqref{eq:matmom} and then a sufficient one-letter test.

\subsection{Qualitative transversality}

Let $\cK$ be the closure of all support products divided by their norms, including the identity. It is compact. Put $r=\min_{G\in\cK}\rank G$. Then for some $a\in(0,1]$,
\begin{equation}\label{eq:rank}
                     s_r(G)\ge a\norm G
\end{equation}
for all products and their normalized limits. Any nonzero product of such limits, renormalized, belongs to $\cK$ by approximation. When $r=d$ all directional, cut and log norm versus log spectral radius losses are at most $\log(1/a)$ by least stretch. For the remaining case the next lemma identifies the relevant planes.

\begin{lemma}\label{lem:plane}
On a two-sided stationary realization, almost surely all limits of normalized past products $A_0\cdots A_{1-n}$ have the same image $E$ of dimension $r$. All limits of normalized forward products $B_n=A_n\cdots A_1$ have the same row space $H$ of dimension $r$. Neither random plane is contained in a given proper hyperplane with positive probability. For $r<d$ one has $s_{r+1}(B_n)/\norm{B_n}\to0$ almost surely. Moreover
\begin{equation}\label{eq:inputs}
 \lim_{\delta\downarrow0}\sup_{\norm v=1}
 \Prob\left\{\inf_{n\ge1}\frac{\norm{B_nv}}{\norm{B_n}}\le\delta\right\}=0 .
\end{equation}
The statements apply also to the reversed transposed process.
\end{lemma}

\begin{proof}
Take the natural extension if necessary and work on the matrix sequence space. Transposition preserves strong irreducibility. Indeed if a finite union is invariant under the transposes, its largest-dimensional distinct members are permuted, since a real vector space cannot be a finite union of proper subspaces. Taking their annihilators gives a permuted family for the original generators.

On the product of the two-sided sequence space and projective space use the transformation $(x,[v])\mapsto(\shift x,[A_1v])$. Start from a fixed line over the stationary base and take Ces\`aro averages of forward images. The base marginal is fixed and the fiber compact, so tightness gives a weak subsequential limit. Continuity gives an invariant probability. At each iterate the present line is a function of the past, so the joint law of (past, line) and future is between $C^{\pm1}$ times the product of these marginals. Averaging preserves the bounds because the future marginal is fixed. Weak passage preserves them by testing nonnegative continuous functions.

Let $\zeta$ be the line marginal. With $P^{(n)}=A_0\cdots A_{1-n}$, the conditional law of the present line given the last $n$ past matrices lies between $C^{\pm1}$ times $P^{(n)}_*\zeta$. Indeed apply the lift comparison at time $-n$ and push the earlier line forward. Suppose some proper subspace $J$ has positive $\zeta$-mass and choose one of least dimension. Distinct subspaces of that dimension intersect in null sets, hence at each positive mass threshold there are only finitely many. Conditional probabilities of $J$ converge by the martingale convergence theorem to a variable of positive expectation. By taking a countable choice of threshold, on a set of positive probability the spaces $(P^{(n)})^{-1}J$ must eventually lie in a single finite family. From each member there is an inverse word that leaves the family. Otherwise the finite inverse orbit would be permuted by every inverse generator and thus by every generator. Exiting is open, so by full support and the reversed lower comparison there is a fixed positive conditional probability of exiting within a fixed bounded number of further letters from any member. Iterating rules out eventual confinement. Thus $\zeta$ gives zero mass to every proper subspace.

By martingale convergence on a countable determining family, the conditional line laws have an almost sure weak limit. Along any subsequence $P^{(n)}/\norm{P^{(n)}}\to D$, the pushforwards converge to $D_*\zeta$ by nullity of $\ker D$. The limiting conditional law is comparable to this pushforward and spans exactly $\im D$, since the inverse image of a proper subspace of $\im D$ is proper. This identifies a common measurable image plane for all such limits. Its containment in any fixed hyperplane has probability zero, by averaging the conditional measure.

To see that rank $r$ is attained on almost every path, fix $D_0\in\cK$ of rank $r<d$. For each $G\in\cK$, irreducibility supplies a support word with product $B$ such that $GBD_0\ne0$. Indeed the orbit of any nonzero vector in $\im D_0$ spans the space. The product has rank $r$ by minimality. Approximate $D_0$ by a normalized word. At any fixed tolerance this gives a right extension making $s_{r+1}/s_1$ smaller than the tolerance, robustly in $G$ and the extending letters. Compactness supplies a finite menu of such extensions. The reversed lower comparison gives a common positive success probability within a bounded length, after any exposed past. Repeated trials from arbitrary depths, for a countable sequence of tolerances tending to zero, give a rank-$r$ accumulation point. All other limits have the same image. For $r=d$ the assertion is automatic.

Apply this argument to reversed transposes for the forward row space. Compactness now gives the singular ratio assertion. For each fixed $v$ the infimum in \eqref{eq:inputs} is positive almost surely, since otherwise some limit would kill $v$. This infimum is a 1-Lipschitz function of $v$ on every path. Taking a convergent subsequence of any proposed exceptional sequence of unit vectors proves uniformity in \eqref{eq:inputs}.
\end{proof}

\subsection{An exact cut test}
Take $E,H$ \emph{independently} from the two marginal plane laws of Lemma~\ref{lem:plane}. Write $\Pi$ for orthogonal projection and
\[
                J=-\log\norm{\Pi_H\Pi_E} .
\]
The norm is the largest principal cosine. It is positive almost surely by fixing a unit vector in $E$ and using the hyperplane assertion for $H$. Thus $0\le J<\infty$ almost surely, with $J=0$ when the planes intersect nontrivially.

\begin{proposition}\label{prop:boundary}
For any $q>0$,
\[
 \E J^q<\infty\quad\Longleftrightarrow\quad
                     \sup_{k,m\ge1}\E\Delta_{k,m}^q<\infty .
\]
In this case the finite losses have a common tail bound $T(t)$ with $\int_0^\infty t^{q-1}T(t)\,dt<\infty$.
\end{proposition}
\begin{proof}
On independent left and right half paths let $U_k,V_m$ be the products nearest the boundary. For limits $U,V$ of their normalized products, $U$ maps its unit ball onto an ellipsoid containing the radius-$a$ ball in $E$. The matrix $V$ kills $H^\perp$ and has minimum stretch at least $a$ on $H$. Hence
\[
 a^2\norm{\Pi_H\Pi_E}\le\norm{VU}\le\norm{\Pi_H\Pi_E}.
\]
Taking simultaneous subsequences and using compactness gives
\begin{equation}\label{eq:fatou}
 J\le\liminf_s\Delta(U_s,V_s)\le\limsup_s\Delta(U_s,V_s)
       \le J+2\log(1/a).
\end{equation}
Necessity follows by Fatou and the lower comparison at the boundary.

For sufficiency extend fixed central words of lengths $k,m$ to equal lengths $s>\max(k,m)$ by adding a product $P$ earlier on the left and $S$ later on the right. Conditional on the central words, with probability at least $1/2$,
\[
 \norm{U_kP}\ge b_0\norm{U_k}\norm P,\qquad
 \norm{SV_m}\ge b_0\norm S\norm{V_m}
\]
for some $b_0>0$ independent of the lengths and central words. Use \eqref{eq:inputs} for $P^*$ on a top right direction of $U_k$ and for $S$ on a top output direction of $V_m$, paying $C$ for each conditional failure probability. On this event submultiplicativity gives
$\Delta(U_s,V_s)\ge\Delta(U_k,V_m)-2\log(1/b_0)$. For each $s$ the long-loss probability thus bounds half the shifted short-loss probability. The probability of the limsup of the long-loss events is at least the limsup of their probabilities. Using \eqref{eq:fatou} and returning to the adjacent law gives
\begin{equation}\label{eq:domcut}
 \Prob\{\Delta_{k,m}>t+2\log(1/b_0)+2\log(1/a)\}
 \le 2C\Prob\{J\ge t\}\qquad(t>0).
\end{equation}
No common successful extension at all lengths is needed.
\end{proof}

\section{One-sided tests and two exceptional letters}\label{sec:tails}

The following bounds make the geometric moment condition accessible from the marginal law. Call a prescribed single-site event a mark. For an intersection $M$ of at most two marks at distinct deterministic positions write $p_M$ for the product of their marginal probabilities, including $p_M=1$ for no marks.

\begin{theorem}\label{thm:tails}
For suitable $K,c>0$ set
\[
 T_h(t)=K\sum_{j\ge1} e^{-cj}p(t/(Kj))^h,\qquad h=1,2 .
\]
Uniformly over deterministic lengths, cuts and unit vectors, for $t>0$,
\begin{equation}\label{eq:tails}
 \Prob\{D_{B_n}(v)>t\}\le T_1(t),\qquad
 \Prob\{\Delta_{k,m}>t\}\le T_2(t).
\end{equation}
For $r<d$ one also has
\begin{equation}\label{eq:singgap}
 \Prob\{s_{r+1}(B_n)>K e^{-cn}\norm{B_n},\ M\}
                 \le K e^{-cn}p_M .
\end{equation}
In particular, for $N=N(A)$ and $N'$ an independent copy,
\begin{equation}\label{eq:iq}
 I_q=\E\min(N,N')^q=q\int_0^\infty t^{q-1}p(t)^2\,dt<\infty
\end{equation}
suffices for a common integrable $q$-power tail of the cut losses. In particular $I_2\le(\E N)^2$.
\end{theorem}

\subsection{A good block}
Suppose $r<d$. Fix $\epsilon=2^{-40}$. By Lemma~\ref{lem:plane} choose $0<b<1$ such that for a product $H$ of any length each of the failures
\[
                 \norm{Hv}<b\norm H,\qquad \norm{H^*u}<b\norm H
\]
has probability at most $\epsilon/(2C)$ for deterministic unit inputs. Choose $\eta>0$ sufficiently small as below, then a fixed length $l$ such that $s_{r+1}(H)>\eta\norm H$ has probability at most $\epsilon/(2C)$ for a block of that length. Include this last failure in each of the two tests. The forward input $v$ may depend on the preceding letters and the backward input $u$ on the following letters. The conditional probability of failure in the respective direction is at most $\epsilon$.

In a full product $SHP$ take $v$ a top output of $P$ and $u$ a top output of $S^*$. Singular inputs can be chosen measurably by projecting the first available basis vector on a top singular space and normalizing. With both tests passed,
\begin{equation}\label{eq:triple}
          \norm{SHP}\ge\kappa\norm S\norm H\norm P,
          \qquad \kappa=ab^2/2 .
\end{equation}
Indeed normalize $S,H$ separately. The backward test gives $\norm{SH}\ge b$, so $s_r(SH)\ge ab$ by \eqref{eq:rank}. Restricting $SH$ to the top $r$ right singular space of $H$ gives minimum stretch at least $ab-\eta$, by discarding an operator of norm at most $\eta$ and using the singular value perturbation bound. Any passing $v$ has projection of length at least $b-\eta$ there. The discarded part costs at most $\eta$. Choose $\eta$ with
$(ab-\eta)(b-\eta)-\eta\ge\kappa$. Thus $\norm{SHv}\ge\kappa$ for any passing forward input. Testing on a maximizing input of $P$ gives \eqref{eq:triple}.

\subsection{Counting in one filtration at a time}
For $s$ prescribed disjoint $l$-blocks with forward tests adapted from the left,
\begin{equation}\label{eq:marks}
 \Prob\{M,\ \text{all $s$ tests fail}\}
             \le C^2 p_M\,\epsilon^{\max(0,s-2)} .
\end{equation}
Drop the tests meeting either marked site. The remaining tested blocks and marked sites are disjoint. In chronological order each requirement has conditional probability at most $\epsilon$ for a test or $C$ times the marginal probability for a mark. Iterate conditional expectation starting at the last requirement. The same proof works in reverse for backward tests. It includes marks outside the tested interval. Thus among $k$ fixed blocks the probability of $M$ and at least $k/8$ failures of a given orientation is at most $K e^{-ck}p_M$, by summing over at most $2^k$ subsets. In particular if no block passes both tests, one orientation fails on at least half. This does not condition a test on both exteriors. A deterministic cyclic rotation of a finite sample changes its law by factors at most $C^2$, by comparing the two orders with independent pieces. The estimates apply to each such rotation.

\subsection{Separation with marks}
Define $g(G)=\norm{\bigwedge^{r+1}G}/\norm G^{r+1}$. It lies between $a^r s_{r+1}(G)/\norm G$ and one. Require also $\eta\kappa^{-(r+1)}\le1/2$. By exterior submultiplicativity and \eqref{eq:triple}, $g(SHP)\le g(P)/2$ at a double success.

Lay out $k=\lfloor n/l\rfloor$ blocks and a final remainder. In the current prefix take the rightmost double success and remove it and all following letters. Recompute backward tests at the new endpoint and repeat until no success remains. If at least $k/4$ blocks are selected, $g(B_n)\le2^{-k/4}$. Otherwise prescribe the entire set of selected indices. An unselected block failed a test when inspected in the prefix ending just before the next selected block to its right, or at the original endpoint when there is none. These prescribed endpoints are deterministic. Forward inputs use the actual prefix and each backward input uses only letters to its right up to the prescribed endpoint. More than $3k/4$ blocks were skipped, hence at least $3k/8$ failures occurred in one direction. Dropping the other constraints and summing \eqref{eq:marks} over selected sets, orientations and failure subsets gives the bound
\[
       2\cdot4^k C^2 p_M\,\epsilon^{\max(0,\lceil3k/8\rceil-2)}.
\]
This is exponentially small in $k$ times $p_M$, proving \eqref{eq:singgap} with a change of constants for short words.

\subsection{Searching from a cut}
For a vector start at the beginning of the sample and test successive complete $l$-blocks. Use the normalized image of the given vector under the preceding product as forward input. At a double success the vector version of \eqref{eq:triple} bounds the total loss by $\log(1/\kappa)$ plus the sum of $N(A_i)$ preceding that block. With no success the sum over the whole word suffices.

For a matrix cut use the top output tests in \eqref{eq:triple} relative to the full word. The loss at either boundary of a double success is at most $\log(1/\kappa)$. Moving a cut past a letter $A$ changes the loss by at most $N(A)$, since both changes of log norm in the direction of adding $A$ lie in $[-\log\norm{A^{-1}},\log\norm A]$. At an endpoint the loss is zero.

Search in complete $l$-blocks outward on each side of the cut. On each side use the index of the first double success or one plus the number of complete blocks if none passes, using the endpoint then. Let $J_0$ be the larger index, or the sole index for a vector. For every $j\ge1$,
\begin{equation}\label{eq:search}
                 \Prob(M,\ J_0\ge j)\le K e^{-cj}p_M .
\end{equation}
Indeed at least one search had $j-1$ unsuccessful blocks, so the preceding one-direction count applies. On $\{J_0=j\}$ the loss is bounded by a constant plus the sum of condition logs over the nearest at most $jl$ letters on each side \emph{separately}. Thus for $t>2\log(1/\kappa)$ a cut loss greater than $t$ needs a letter with $N>t/(2jl)$ in each window. For a vector one letter is needed. Sum \eqref{eq:search} with these marks over at most $(1+jl)^2$ choices of positions, then over $j$, absorbing the polynomial into the exponential. This proves \eqref{eq:tails} at large $t$. For bounded $t$ enlarge $K$ using $p(t_0)>0$ at some $t_0>0$, unless the matrices are conformal almost surely, when the losses vanish. This also covers the bounded losses at $r=d$.

Finally integrate the tails after the change of variables $u=t/(Kj)$. The cost $\sum_j e^{-cj}j^q$ is finite. This gives \eqref{eq:iq} for cuts and the corresponding conclusion under $\E N^q<\infty$ for vectors. The bound for $I_2$ follows from $\min(N,N')^2\le NN'$. This completes the proof of Theorem~\ref{thm:tails}.

\begin{remark}
The square in \eqref{eq:tails} has a simple obstruction to improvement. Independently at each site take an irrational planar rotation with probability $1/2$ and each of $\operatorname{diag}(1,e^{-T})$, $\operatorname{diag}(e^{-T},1)$ with probability $1/4$, drawing $T>0$ from the same law for either type. The rotation rules out finite invariant line families. Opposite types on adjacent letters have loss exactly $\min(T_1,T_2)$. Thus $\Prob\{\Delta_{1,1}>t\}=p(t)^2/2$ for $t>0$, since $p(t)=\Prob(T>t)/2$ and the other pairs have zero loss. In particular this family requires $I_q<\infty$ for a finite cut moment of order $q$. A tail $p(t)\sim 1/(t\log t)$ at infinity gives $I_2<\infty$ even though $\E N=\infty$.
\end{remark}

\section{A kernel determined by the joint support}\label{sec:kernel}

\begin{proof}[Proof of Theorem~\ref{thm:corrected}]
The error on joining two words for $f_i$ is $-\Delta$ in its representation. Thus \eqref{eq:matmom} gives the joining theorem with a constant envelope and coordinatewise subadditivity. This proves the mean, covariance and joint path limits for $f$. For each fixed input, \eqref{eq:inputs} gives an almost surely bounded loss over all prefixes. Spectral transfer follows from \app{app:spectral}. Under $\E N^2<\infty$, \eqref{eq:tails} and the spectral estimate in that appendix give bounded $L^2$ errors. Cauchy--Schwarz then gives the claimed joint covariance rates and the mean errors are bounded.

\emph{From zero variance to a uniform word bound.}
Write $X(w)=\theta\cdot(f(w)-|w|\lambda_f)$. If $\theta\in\ker Q_f$, Theorem~\ref{thm:join} applied to this signed projection gives $\sup_n\norm{X_n}_2<\infty$. Only uniform tightness of these scores will be used in the insertion step.

Fix any deterministic middle word $w$ and draw independent ordinary exterior words $u,z$ of arbitrary lengths. The difference $X(uwz)-X(w)$ is tight uniformly over $w$ and all lengths. Indeed $X(u),X(z)$ are tight. In each coordinate the loss joining $u$ to $w$ is at most $D_{B(u)^*}(v)$ with $v$ a top right direction of $B(w)$, by testing $B(u)^*B(w)^*$ on a maximizing vector of $B(w)^*$. For the next join, after fixing $u,w$, use $D_{B(z)}(v')$ with $v'$ a top output of $B(w)B(u)$. Apply Lemma~\ref{lem:plane} in both orientations. This step needs no moment of the loss against a prescribed word.

For an $m$-word event $A$ of positive probability write $A_j=\shift^{-j}A$ for $0\le j\le n-m$. Given $A_j$ the law of the three pieces is bounded by $C^2$ times the product of ordinary exterior laws and a middle law conditioned on $A$, by stationarity and two cuts. Choose $K$ by the preceding tightness so that the conditional probability of
$|X_n-X_m\circ\shift^j|>K$ is at most $1/4$ uniformly in all these choices. Choose $H$ with $\sup_n\Prob(|X_n|>H)<1/4$. If $A=\{|X_m|>H+K\}$ had positive probability, every conditional probability of $|X_n|>H$ given $A_j$ would be at least $3/4$. But the average of these conditional probabilities differs from $\Prob(|X_n|>H)$ by at most
\[
 \E\left|\frac{\sum_{j=0}^{n-m}\ind_{A_j}}
                   {(n-m+1)\Prob(A)}-1\right|\longrightarrow0
\]
by ergodicity at fixed $m,A$. This contradiction gives a uniform almost sure bound at every length. Continuity and support $\cS^m$ give the bound on every word. Conversely the word bound implies zero variance rate. Applying the bound to powers of any word and using the spectral radius formula gives the last relation in \eqref{eq:kernel} with $d_\theta=\theta\cdot\lambda_f$.

\emph{Simultaneous closing.}
We show that a finite set of words suffices to append to each $w$ some $u$ for which
\begin{equation}\label{eq:close}
                  |L_i(wu)-F_i(w)|\le K\quad\text{for all }i .
\end{equation}
We give the algebraic argument because a separate choice of $u$ in each coordinate would not prove the assertion for signed combinations.

Let $\Gamma$ be the tuple semigroup including the identity in the direct sum of matrix spaces. Take the least finite union $\mathcal V$ of linear spaces containing $\Gamma$, using irredundant components. Such unions are closed under intersection of two, and descending chains terminate. Indeed a space in a finite union lies in one component, so in a proper descent some components are replaced by finitely many of smaller dimension. The counts by dimension decrease lexicographically starting with the largest dimension. A minimal union is thus least by intersection. Word points in any component escape every finite union of proper subspaces of that component, since otherwise it could be replaced by that union.

Left multiplication by a tuple word maps $\mathcal V$ into itself by minimality applied to the inverse image. It permutes the components of largest dimension by invertibility, and no smaller component can map inside their union, since its inverse image is already that union. Descend through the dimensions to obtain a permutation of all components. Let $\Gamma_0$ consist of the words with trivial permutation. It acts irreducibly in each coordinate. In fact, for a nonzero proper subspace invariant under $\Gamma_0$, all words with permutation $\pi$ would send it to the same space, since multiplying on the left by a fixed word $H_\pi$ with inverse permutation brings them into $\Gamma_0$. Such a word exists by taking powers. Invariance here gives equality by invertibility. The orbit would give a forbidden finite invariant union.

Take any limit $(D_i)_i$ of coordinatewise normalized products along words of common permutation $\pi$, passing to a subsequence as needed. Each $T_i=H_{\pi,i}D_i\ne0$ belongs to the unital algebra spanned by the $i$th images of $\Gamma_0$. The trace functional $Y\mapsto\tr(YT_i)$ does not vanish identically on this algebra. Choose $v$ with $T_i v\ne0$. By irreducibility the algebra applied to $T_i v$ spans and hence equals the whole space. Some $Y$ sends $T_i v$ to $v$. Identical trace vanishing would give $\tr((YT_i)^k)=0$ for every $k\ge1$, by using $(YT_i)^{k-1}Y$ in the functional. Newton's identities contradict the eigenvalue one.

A component containing the identity contains all of $\Gamma_0$, since each such word preserves that component. The finitely many tuple functionals $G\mapsto\tr(G_iT_i)$ are thus nonzero on it. Escape their kernels with one word $G$. The tuple $GH_\pi$ has nonzero traces against all $D_i$. By continuity and compactness of the normalized tuple closure a finite menu gives a common positive lower bound on these absolute traces for some choice in the menu at each word. Now $\rho(B)\ge|\tr B|/\dim B$ and submultiplicativity prove \eqref{eq:close}.

Finally the additive corrections and lengths on the menu are bounded. If the last relation in \eqref{eq:kernel} holds, apply it to $wu$ with \eqref{eq:close}. It gives $\big|\theta\cdot f(w)-d_\theta |w|\big|\le K_\theta$. Taking expectations and dividing by length identifies $d_\theta=\theta\cdot\lambda_f$. This proves the uniform word bound and completes the equivalences.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matrixbasic}]
Take $h_i=0$. The stated logarithmic moment controls $F_i(x_1)$ and $N(A^i)$ in $L^2$. Theorem~\ref{thm:tails} gives \eqref{eq:matmom}. Kingman's subadditive ergodic theorem identifies the mean slopes with the top Lyapunov exponents, since log norms are bounded below by minus the sum of the inverse log-norm positive parts. Apply Theorem~\ref{thm:corrected}.
\end{proof}

\begin{example}[Different moment requirements]\label{ex:transfer}
Mix the identity, a rotation through an irrational multiple of $\pi$, $\operatorname{diag}(1,e^{-1})$ and matrices
\[
                  A_t=\begin{pmatrix}0&1\\ e^{-t}&0\end{pmatrix}
\]
with positive probabilities, independently at each site. Let $t\ge1$ have finite mean and infinite second moment. All one-letter norms equal one, the rotation ensures strong irreducibility, and $I_2<\infty$. A first letter of the last type followed only by identities gives $F_n=0$, $L_n=-t/2$ and $\log\norm{B_ne_1}=-t$. Thus at every fixed length the latter two statistics lack second moments, despite the joint weak path limit.
\end{example}

\appendix
\section{Differentiability by counting cuts under a tilt}\label{app:tilt}

We prove the differentiability assertion deferred in Theorem~\ref{thm:pressure}. Suppose $M(t)\le K(2+t)^\kappa$. Fix $q>0$ and put
\[
 \theta=\min(q,1/q),\quad \lambda=\kappa|q-1|,\quad
 \xi=\kappa(1-\theta),\quad p_*=(\kappa+2\lambda)(1-\theta).
\]
We prove differentiability whenever
\begin{equation}\label{eq:condition}
                   \theta>2\lambda+\xi+2(3\lambda+\xi)/\theta .
\end{equation}
The case $q=1$ follows already from \eqref{eq:expansion}. We work throughout with the original law. Constants in this appendix may depend on $q$.

\subsection{Comparison on events}
Use integer times through $2N$ and the unnormalized finite measures on paths
\begin{align*}
 dQ_n&=e^{-nP(q)}p_n(O_n)^{q-1}\,d\mu,\\
 dB_{i,j}&=e^{-nP(q)}
    [p_i(O_i)p_j(O_j\circ S_i)]^{q-1}\,d\mu,\qquad i+j=n .
\end{align*}
Write $Q(1)$ for total mass. The bound \eqref{eq:fv} gives
\begin{equation}\label{eq:mass}
 K^{-1}N^{-\lambda}\le Q_n(1)\le K N^\lambda,\qquad
 B_{i,j}(1)\le K N^{2\lambda}\qquad(N\ge2).
\end{equation}
Indeed the weights $2^{-j}$ in \eqref{eq:fv} sum to one and $\sum j2^{-j}<\infty$. For events $A,B$ specified by the respective stopped words,
\begin{equation}\label{eq:splitmass}
 B_{i,j}(A\cap S_i^{-1}B)\ratio C Q_i(A)Q_j(B)
\end{equation}
by summing over stopped words. We need in addition, for \emph{any} path event $G$,
\begin{equation}\label{eq:event}
 Q_n(G)\le K N^{p_*}B_{i,j}(G)^\theta,\qquad
 B_{i,j}(G)\le K N^{p_*}Q_n(G)^\theta .
\end{equation}

To prove this, use the actual pair marginal $b_x$ in place of the product in $B_{i,j}$, at cost at most $C^{|q-1|}$. Let $a_y$ be the terminal mass and $w_{yx}$ the edge mass. Write $w_{yx}(G)$ for the mass of the part of that edge in $G$. For $q>1$ write
\[
 b_x^{q-1}=(a_y^{q-1})^{1/q}(b_x^q/a_y)^{1-1/q}.
\]
The integral of the second base under $\mu$ is $\sum w_{yx}b_x^q/a_y\le M(n)\sum_x b_x^q$. For $0<q<1$ instead use
\[
 b_x^{q-1}=(a_y^{q-1})^q(a_y^q/b_x)^{1-q},
 \qquad \sum w_{yx}a_y^q/b_x\le M(n)\sum_y a_y^q .
\]
Apply H\"older with weights $e^{-nP(q)}w_{yx}(G)$. The first base integrates to $Q_n(G)$. For the second use $w_{yx}(G)\le w_{yx}$ and the full-space bounds above. After normalization its integral is at most $K N^{\kappa+2\lambda}$ by \eqref{eq:mass}, giving precisely the power $p_*$ after raising to $1-\theta$. Exchanging the marginals gives the other direction. The event may distinguish paths inside a single edge.

\subsection{Internal cuts and overshoot}
For every $H>0$ there is $K_H$ such that, for all sufficiently large $N$ and $n\le2N$,
\begin{equation}\label{eq:good}
 Q_n\left\{\max_{\substack{i,j\ge0\\i+j\le n}}
                    |\Delta_{i,j}|>K_H\log N\right\}\le N^{-H}.
\end{equation}
At $k=i+j$ the defect differs up to sign from the log marginal ratio by at most $\log C$. On edges with $b_x<a_y e^{-u}$,
$w_{yx}a_y^{q-1}\le e^{-u}a_y^q$. If $a_y<b_x e^{-u}$, then
$w_{yx}a_y^{q-1}\le a_y^q\le e^{-qu} b_x^q$. Summing by the indicated marginal gives a $Q_k$ bound $K N^{\kappa+2\lambda}e^{-\min(1,q)u}$ by \eqref{eq:mass}.

For $k<n$ this event may depend on letters beyond $\tau_k$. Both words have ended by accumulated cost $k+2b$, so $d_0=\lceil2b/a\rceil$ extra letters suffice. Enlarge the event to all stopped $k$-cylinders on which it is possible. Within each such cylinder some extension of length $d_0$ realizes it, with conditional probability at least $C^{-1}\min_{|w|=d_0}\mu[w]>0$. The $Q_k$ density is constant on the cylinder, so enlargement costs a bounded factor. For this enlarged prefix event, \eqref{eq:splitmass} bounds its $B_{k,n-k}$ mass by its $Q_k$ mass times $C Q_{n-k}(1)$. Apply \eqref{eq:event} and sum over $O(N^2)$ choices of $i,j$. Taking $K_H$ large proves \eqref{eq:good}.

\subsection{Both sides of a putative corner}
Suppose $A_0=-P'_+(q)<-P'_-(q)=B_0$. Choose $c,\delta$ with $\delta>0$ and
$A_0<c-2\delta<c+2\delta<B_0$. Set $Y=I_N/N$. Each of
$\{Y\ge c+2\delta\}$ and $\{Y\le c-2\delta\}$ has $Q_N$ mass at least $N^{-\lambda-o(1)}$ in the sense of lower logarithmic exponent.

Indeed take $z=T_0\log N$ with $T_0$ a large fixed constant. By \eqref{eq:fv} at $q-z/N$ and the supporting line with slope $-B_0$,
\[
                    \int e^{zY}\,dQ_N\ge N^{-\lambda-o(1)} e^{zB_0}.
\]
The contribution below $c+2\delta$ is at most $KN^\lambda e^{z(c+2\delta)}$, negligible when $T_0(B_0-c-2\delta)>2\lambda+1$. For any fixed $\eta>0$ the mass above $B_0+\eta$ is exponentially small in $N$. Use Chernoff with small fixed $h>0$, $P(q-h)-P(q)<h(B_0+\eta/2)$ and \eqref{eq:fv}. Since $Y$ is uniformly bounded this extreme part is negligible even after weighting. On the remaining high interval the integrand is at most $e^{z(B_0+\eta)}$. The lower logarithmic exponent for the mass is at least $-\lambda-T_0\eta$. Let $\eta\downarrow0$ after taking the liminf. For the lower interval use $-z$ and the supporting slope $-A_0$, choosing $T_0(c-2\delta-A_0)>2\lambda+1$. The contribution above $c-2\delta$ is then negligible and the mass below $A_0-\eta$ is exponentially small by $q+h$. This proves both claims without a loss in the exponent depending on the width of the corner.

\subsection{Counting the two requirements on one path}
Fix $H>10+10\lambda+10\kappa$ and set $b_N=K_H\log N$. Call a path good at $n$ if it avoids the event in \eqref{eq:good}. For $i,j\ge1$ let $\cL_i$ require a strict final record for $I_k-(c+\delta)k$ over integer $0\le k\le i$. Let $\cR_j$ require
\[
                  I_l-cl\le b_N-\delta l\qquad(0\le l\le j)
\]
at integer prefixes. Each is determined by its stopped prefix. Set
$L_N'=\sum_{i=1}^N Q_i(\cL_i)$ and $R_N'=\sum_{j=1}^NQ_j(\cR_j)$.

On good paths at $N$ the integer information increments have magnitude at most $b_N+K$ by splitting off duration one. Thus a high terminal produces at least a constant times $N/\log N$ strict left records, since its excess over the line of slope $c+\delta$ is at least $\delta N$. On a low terminal read $I_k-(c-\delta)k$ backwards from $N$ to zero. It starts below $-\delta N$ and ends at zero. The same increment bound gives at least a constant times $N/\log N$ strict records in this direction. At each such $i<N$,
\[
                I_{i+l}-I_i<(c-\delta)l\qquad(1\le l\le N-i).
\]
Goodness implies $\cR_{N-i}$ on the fresh tail by \eqref{eq:obsdef}. Removing endpoint indices changes the counts by at most two. Integrating these counts under $Q_N$, using \eqref{eq:good} and the two terminal mass bounds, gives at least $N^{1-\lambda-o(1)}$ for each sum of the corresponding event masses over the cuts.

By \eqref{eq:event} and \eqref{eq:splitmass}, the $Q_N$ mass of the left requirement at $i$ is at most $K N^{p_*+\theta\lambda}Q_i(\cL_i)^\theta$. The fresh right requirement has the corresponding bound with $Q_{N-i}(\cR_{N-i})$. Concavity now gives, for either $U_N=L_N'$ or $R_N'$,
\[
 N^{1-\lambda-o(1)}\le K N^{p_*+\theta\lambda+1-\theta}U_N^\theta,
 \qquad U_N\ge N^{1-(3\lambda+\xi)/\theta-o(1)},
\]
since $\lambda+p_*+\theta\lambda=(3-\theta)\lambda+\xi$.

For $n=i+j\le2N$, $1\le i,j\le N$, put $G_i=\cL_i\cap S_i^{-1}\cR_j$, with $n$ understood. On a good path at $n$ the value $I_i-ci$ exceeds all earlier values of $I_k-ck$, and all extensions of length $l\le j$ are at most $I_i-ci+2b_N-\delta l$ by the right requirement and the same path's defect bound. A maximizer therefore lies in $[i,i+2b_N/\delta]$. Only $O(\log N)$ such indices $i$ are possible on one good path. The bad paths cost $O(N^{1-H})$ in the sum. Thus
$\sum_{i+j=n}Q_n(G_i)\le N^{\lambda+o(1)}$.
Use \eqref{eq:event} in reverse and concavity at each fixed $n$, and sum over $n$. By \eqref{eq:splitmass},
\[
 L_N'R_N'\le K\sum_{n\le2N}\sum_{i+j=n} B_{i,j}(G_i)
 \le N^{2-\theta+p_*+\theta\lambda+o(1)}
 \le N^{2-\theta+2\lambda+\xi+o(1)} .
\]
The two lower bounds contradict this under \eqref{eq:condition}. In particular $\theta\ge15/16$ and $\lambda,\xi\le1/16$ suffice, as holds in the stated neighborhood. For subpolynomial growth choose $\kappa>0$ arbitrarily small for each fixed $q>0$. This finishes the differentiability proof.

\section{Iterated logarithms and a limit of the sign criterion}\label{app:lil}

\subsection{Two signs at the usual scale}
Under the assumptions of Proposition~\ref{prop:clock}, suppose $v>0$. Set $Z_m=I_m-Dm$, $l_n=\log\log n$ and $A_n=\sqrt{2vn l_n}$ for large $n$. For $m/n\to d_0>0$ and $\alpha>0$ we first prove
\begin{equation}\label{eq:liltail}
 \lim_{n\to\infty}l_n^{-1}\log\mu\{\pm Z_m>\alpha A_n\}=-\alpha^2/d_0.
\end{equation}
For $Y_n=\pm Z_m/A_n$ and fixed $z$, \eqref{eq:fv} and \eqref{eq:expansion} give
$l_n^{-1}\log\E e^{z l_nY_n}\to d_0z^2/4$. Indeed the finite-volume cost is $O(1)+|z|l_n o(\sqrt m)/A_n=o(l_n)$. Optimize Chernoff for the upper bound. For the lower bound normalize the tilt $e^{z l_nY_n}$ with $z=2(\alpha+\epsilon)/d_0$. Under this law $Y_n$ lies in $(\alpha,\alpha+2\epsilon)$ with probability tending to one. For instance the upper deviation has logarithmic exponent at most $-h\epsilon+d_0 h^2/4<0$ by evaluating the transform at $z+h$ for small $h>0$, and $z-h$ gives the lower deviation. Removing the tilt on this interval gives exponent at least $d_0z^2/4-z(\alpha+2\epsilon)$. Let $\epsilon\downarrow0$.

At the first integer crossing of $(1+\epsilon)A_N$ by the chosen sign through $N$, the event of crossing at $k$ is determined by the word at $\tau_k$. By \eqref{eq:oneblock}, the upper comparison and Markov's inequality, the fresh signed $Z_{N-k}$ is at least $-\epsilon A_N/4$ with conditional probability at least $1/2$ for all large $N$. The unconditional chance any of the $N+1$ joins exceeds $\epsilon A_N/4$ in magnitude is $O(N e^{-c_\epsilon A_N})$ by \eqref{eq:obsdef}. Half the crossing probability is therefore bounded by the endpoint probability at $(1+\epsilon/2)A_N$ plus this error. On $N_j=\lfloor b_0^j\rfloor$, $b_0>1$, \eqref{eq:liltail} makes the bound summable. Bracket consecutive indices, then let $b_0\downarrow1$ and $\epsilon\downarrow0$ along countable choices. This proves the upper bound one for both limsups.

For the reverse bound take $0<\epsilon<1$ and choose $b_0$ large with $2/\sqrt{b_0}<\epsilon/2$ and $(1-\epsilon/2)^2/(1-1/b_0)<1$. From the stop at $N_{j-1}$ test a fresh duration $N_j-N_{j-1}$ at threshold $(1-\epsilon/2)A_{N_j}$ for the given sign. The conditional success probability is at least $C^{-1}$ times the fresh probability. These deterministic lower bounds have divergent sum even along even $j$ by \eqref{eq:liltail}. The previous even trial ends by cost $N_{j-2}+2b<N_{j-1}$ eventually. Thus earlier tested events are known before the current trial. Iterating the conditional failure bounds gives infinitely many successes almost surely. By \eqref{eq:obsdef} the join is eventually $O(d(N_j)+\log j)=o(A_{N_j})$. The two upper bounds already proved control $|Z_{N_{j-1}}|$ by $2A_{N_{j-1}}$ eventually. Letting $\epsilon\downarrow0$ gives both limsups equal to one. Under \eqref{eq:spatial} the integer ball errors from \secnum{sec:geometry} are $o(A_n)$ almost surely by their exponential tails. Monotonicity and $A_{n+1}/A_n\to1$ give the conclusion at all real ball times.

\subsection{Polynomial incidence can conceal an entropy deficit}\label{sec:abstractexample}

Here the inputs are independent and uniform on $\{1,\ldots,8\}\times\{1,\ldots,16\}$, written $(A_i,B_i)$, and costs are one. Call $A_i=1$ a success. A path from $k$ to $i>k$ visits a strictly increasing list of sites starting at $k$ and ending at $i$, landing only on successes after its starting site. A jump of length $d$ earns $1-c(d)$ with $c(d)=\lceil3\log_2 d\rceil$. Mark $i$ if for every $0\le k<i$ some path from $k$ to $i$ has total reward at least one. The paths may depend on $k$. At time $t$ report all $A$-letters through $n=\lceil t\rceil$ and exactly the $B$-letters at marked sites. The first string determines the marked positions. If $H_n$ counts them then
\[
                        I_t=n\log8+H_n\log16 .
\]

On concatenating two words of total length $n$, marks in the first persist and any global mark in the second is a fresh mark there, by restriction of starting sites. From any earlier starting site outside the second word one can jump to its first fresh mark for reward at least $1-c(n)$. From each fresh mark one can reach the next for at least one further unit. Thus all fresh marks of rank greater than $c(n)$ persist. The pair determines the terminal output, and conversely at most $c(n)$ suppressed $B$-letters must be filled in. For real times the sum of the two fresh lengths exceeds the terminal length by at most one. First complete the missing last letter with at most 128 choices when recovering the pair. In the other direction truncate the concatenated output, since marking depends only on the prefix. As $16^{c(n)}\le16n^{12}$ this gives $M(t)\le K(2+t)^{12}$.

Let $\tau$ be the first mark, possibly infinite, and $p_n^*=\Prob(\tau=n)$. Put $a_d=2^{1-c(d)}/8\le d^{-3}/4$ and $\rho=\sum_{d\ge1}a_d<1/2$, using the integral bound for the series. The expected sum of $2^{\rm reward}$ over paths from zero to $n$ with $j$ landings is $a^{*j}(n)$ by independence at distinct sites. A mark requires a path of reward at least one from zero. Hence
\[
 p_n^*\le\tfrac12\sum_{j\ge1}a^{*j}(n),\qquad
 \tfrac18\le p=\sum_n p_n^*\le\frac{\rho}{2(1-\rho)}<1,\qquad
 m_*=\sum_n n p_n^*<\infty .
\]
For the last inequality sum $j\rho^{j-1}\sum d a_d$. After a mark the future marks agree exactly with fresh ones. Earlier starts can first reach the mark, then follow the path from it, and the converse follows by restriction. Independence after the first mark gives $\Prob(H_\infty\ge j)=p^j$. In particular $\sup_t\E(I_t-t\log8)^2<\infty$, so $D=\log8$ and $v=0$. An all-success string marks every site and gives at least $16^n$ outputs. Thus $s\ge\log16>D$.

This example also has a corner at a positive order. Put $\beta=(1-q)\log16$ and $U_n=\E e^{\beta H_n}$. The limit $f(\beta)=\lim n^{-1}\log U_n$ exists by \eqref{eq:fv}, since
$P(q)=(1-q)\log8+f(\beta)$. Up to $\beta_c=-\log p$ the geometric tail gives $U_n=O(n+1)$, and the event of no mark gives $U_n\ge1-p$. Thus $f=0$ there. Above $\beta_c$ the first-mark recursion
\[
 U_n=\Prob(\tau>n)+e^\beta\sum_{i=1}^n p_i^* U_{n-i}
\]
implies that for $h>0$ the series $\sum_{n\ge0}U_n e^{-hn}$ converges precisely when $e^\beta\sum_i p_i^* e^{-hi}<1$. Indeed iteration gives a geometric series of nonnegative convolutions with a positive finite transformed forcing term. The abscissa is $f(\beta)$ by existence of the exponential rate, hence the unique positive root of the equality. As $\sum_i p_i^*e^{-hi}=p-m_*h+o(h)$, the right derivative at $\beta_c$ is $p/m_*>0$. The pressure has a corner at $1+\log p/\log16\in(0,1)$.

This observation loses a fresh payload irreversibly when a single failure is prepended to a success. Indeed the only path from zero to that success jumps two sites. Equal products after the same left factor would violate left cancellation for two distinct similarity maps at unit cost. Thus the example leaves the sign at polynomial geometric factor counts undecided.

\section{Spectral radii on the same paths}\label{app:spectral}

We prove the transfer used in Theorem~\ref{thm:corrected}. Let $H_n=F_n-L_n$ in one representation. For $r=d$ the least stretch bound suffices. For $r<d$ we show that, outside events $E_n$ of probability at most $K e^{-cn}$, $H_n$ has a common integrable $q$-power tail whenever the cuts do. On the exceptional events we will have
\begin{equation}\label{eq:badH}
                 \Prob(H_n>t,E_n)\le K n e^{-cn}p(t/n).
\end{equation}

\subsection{Four factors}
Use the constants of \secnum{sec:tails}, with $\eta$ decreased before choosing $l$ if needed. Suppose four factors $G_1,\ldots,G_4$ in cyclic order have $s_{r+1}(G_i)\le\eta\norm{G_i}$ and each cyclic neighbor product has norm at least $b$ times the product of the norms. Then
\begin{equation}\label{eq:circle}
            \rho(G_4G_3G_2G_1)\ge c_0\prod_{i=1}^4\norm{G_i}
\end{equation}
for a fixed $c_0>0$. To prove this, normalize each $\bigwedge^r G_i$ by its norm. Its second singular value is at most $\eta/a$, so it differs from some unit rank-one $x_i y_i^*$ by at most $\eta/a$. By \eqref{eq:rank} the product of two adjacent normalized exterior factors has norm at least $(ab)^r$. Each $|y_{i+1}^*x_i|$ is at least $(ab)^r-2\eta/a$ with cyclic indexing. The trace of the product of the four rank-one matrices is the product of the four pairings. Its difference from the normalized exterior trace is at most $4\binom dr\eta/a$ by telescoping. Choose $\eta$ small enough that the latter trace stays bounded away from zero in absolute value. Use $\rho(\bigwedge^r G)\le\rho(G)^r$, the trace bound on the spectral radius and $\norm{\bigwedge^rG_i}\ge a^r\norm{G_i}^r$ to get \eqref{eq:circle}.

\subsection{A positive proportion of rotations}
For large $n$ take $j=\lfloor n/(8l)\rfloor$ consecutive candidate $l$-blocks at the beginning and $j$ just after $\lfloor n/2\rfloor$. Choose $A$ from the first list and $B$ from the second. In cyclic order write $A,X,B,Y$ for the blocks and intervening arcs. Both arcs have length at least $n/4$. Except on an event $E_n$ with
\[
                  \Prob(E_n\cap M)\le K e^{-cn}p_M
\]
for every choice of marks as in \eqref{eq:marks}, at least $j^2/2$ pairs satisfy the hypotheses of \eqref{eq:circle}. Here are the details.

All intervening arcs have the required singular ratio except with marked probability $Kj^2e^{-cn}p_M$ by \eqref{eq:singgap}, using deterministic rotations for wrapped arcs. Fix $B$. Read from just after $B$ up to just before it, leaving $B$ at the end of the rotated sample for any marks there. Test each $A$ against its prefix $Y$ and suffix $X$ as in \secnum{sec:tails}. Forward success gives $\norm{AY}\ge b\norm A\norm Y$ and backward success gives $\norm{XA}\ge b\norm X\norm A$. Include the ratio test on $A$. By \eqref{eq:marks} in the two orientations at threshold $j/8$, at most $j/4$ choices fail except with marked probability $K e^{-cj}p_M$. Fixing $A$ instead and reading from just after it gives the same count for $B$ and the other two neighbors. The union over the $2j$ fixed choices costs only a polynomial. Each list of requirements loses at most $j^2/4$ pairs, proving the assertion. Short lengths can all be placed in $E_n$.

On $E_n^c$ at least $j/2$ distinct beginning blocks occur in successful pairs. For any such block let $P,S$ be the original prefix and suffix products at the cut just before it. The rotated norm $\norm{PS}$ is at most the product of the four norms, while the spectral radius is unchanged by rotation. Hence \eqref{eq:circle} implies
\[
 H_n\le\log(1/c_0)+\Delta(S,P).
\]
Indeed $\rho(SP)=\rho(PS)\ge c_0\norm{PS}$ and $\norm{SP}\le\norm S\norm P$. The empty prefix has zero cut loss. Write $P_i,S_i$ for the pieces at the $j$ deterministic candidate cuts and let $T$ be the common cut tail of Proposition~\ref{prop:boundary}. For $t>0$,
\[
 \Prob\{H_n>t+\log(1/c_0),\,E_n^c\}
 \le\frac2j\sum_{i=1}^j\Prob\{\Delta(S_i,P_i)>t\}\le 2C^2 T(t).
\]
The first inequality counts all successful beginning blocks. The second compares each deterministic rotation with the ordinary law. This avoids a length factor on the common tail. On $E_n$ use $H_n\le\sum_{i\le n}N(A_i)$ and the one-mark estimate for $E_n$ at each of the $n$ positions to get \eqref{eq:badH}.

When $\E N^2<\infty$, summing \eqref{eq:badH} over $n$ gives an integrable square-tail bound by the change of variables $t=nu$ and $\sum n^3e^{-cn}<\infty$. Under only the uniform cut second moment, the common tail on $E_n^c$ is summable at $\epsilon\sqrt n$ by integration, and $\sum\Prob(E_n)<\infty$. Borel--Cantelli yields $H_n=o(\sqrt n)$ almost surely and therefore $\max_{m\le n}H_m=o(\sqrt n)$ almost surely. This proves the joint weak transfer claimed in \secnum{sec:kernel}.

\section{What independent cycles already give}\label{app:reset}

Two reductions clarify the scope of the dependent cut estimate. First, the absence of a proximality assumption in an independent norm statement can often be handled algebraically. For minimum rank $r$, Benoist and Quint \cite[Lemma 4.13, (4.27)]{BQ} give a strongly irreducible proximal subquotient $\tau$ of the $r$th exterior power with
\[
            rF(g)-K\le\log\norm{\tau(g)}\le rF(g)
\]
on the semigroup, with an adapted norm. For the induced quotient norm, restriction and passage to the quotient bound the logarithmic condition number by $rN(g)$, since the invariant spaces are preserved also by the inverses. Equivalent norms change log norms by bounded amounts. Taking differences at a cut changes $r\Delta$ by at most $3K$ with the displayed comparison, and powers give $\log\rho(\tau(g))=r\log\rho(g)$. Accordingly the independent proximal estimate \cite[Theorem 1.3]{PS} already gives the independent cut moment implication at arbitrary rank, up to bounded shifts. A scalar quotient has zero loss. For corrected scores one should retain the original letter correction multiplied by $r$. Replacing it by the quotient letter log norm in a cancellation statistic could accumulate an error at every site. The main proofs above use the original representations throughout.

\begin{proposition}[Uniform Markov reset]\label{prop:reset}
Suppose letters are functions of a stationary Markov chain on a standard Borel space with invariant law $\pi$ and transition $P$ satisfying
\[
             C^{-1}\pi\le P(x,\cdot)\le C\pi
                  \quad\text{for $\pi$-almost every }x.
\]
Under strong irreducibility the sufficiency of \eqref{eq:iq} for uniform cut moments in this subclass follows from the independent cycle estimate and independent directional transversality alone.
\end{proposition}

\begin{proof}
The chain has \eqref{eq:qb} by the single boundary transition and the letter process inherits it. Take $0<\epsilon<1/C$ and write $P=\epsilon\pi+(1-\epsilon)K$ with $K$ preserving $\pi$. At each transition an independent coin chooses a fresh sample from $\pi$ with probability $\epsilon$, otherwise using $K$. This is the elementary splitting construction of the kind described in \cite[Section 2, (2.1)]{DGM}. From a reset the cycles are independent and identically distributed with geometric lengths $T\ge1$. Conditional on the length each site has marginal $\pi$. In reverse time the chain uses the same splitting with the reversed residual kernel, obtained by interchanging the coordinates in $\pi(dx)K(x,dy)$. Hence a cycle generated outwards to the left, read chronologically, has the same law as a forward cycle. Length-one cycles have positive probability and preserve strong irreducibility of the product law.

Let $p_c$ be the condition-log tail of one cycle product. By subadditivity of $N$ and a union bound, $p_c(t)\le\E[Tp(t/T)]$. Jensen's inequality and rescaling give
\[
 q\int_0^\infty t^{q-1}p_c(t)^2\,dt
       \le \E[T^{q+2}]\, I_q .
\]
Thus the independent estimate gives a common integrable $q$-power tail for losses at fixed cycle counts. One can use just the independent case of Theorem~\ref{thm:tails} here. For directional transversality one needs just Lemma~\ref{lem:plane} for independent cycles.

To recover a deterministic letter cut start two independent stationary halves at the boundary, generating outwards. For the nearest $k,m$ letters require a reset immediately beyond each far end. Conditional on these words and the internal coins this costs exactly $\epsilon^2$. The words then consist of at most $k,m$ whole cycles. Extend at the two far ends to exactly $k,m$ cycles. Given the exposed pieces and coins the numbers of extra cycles are known and these cycles are fresh. As in \eqref{eq:domcut}, test the transpose of the left extension against a top right direction of the left central product and the right extension on a top output of the right central product. Uniformly with probability at least $1/2$ both stretches exceed $b_0$ times the respective norms for some $b_0>0$. Empty extensions pass. On success the enlarged loss is at least the central loss minus $2\log(1/b_0)$.

Let $\Delta^{\rm cyc}_{k,m}$ use the first $k,m$ whole cycles from the boundary on the two independent half paths, always read in chronological order. These fixed counts are defined without any conditioning. On the event of both resets and both successful extensions the products just constructed are exactly those used by $\Delta^{\rm cyc}_{k,m}$. Integrate the conditional success bound and pay $C$ to return from independent halves to the adjacent law. This gives
\[
 \Prob\{\Delta_{k,m}>t+2\log(1/b_0)\}
 \le 2C\epsilon^{-2}\Prob\{\Delta^{\rm cyc}_{k,m}>t\}.
\]
Integrating proves sufficiency without assuming that a count of cycles selected by a letter length is independent of the products.
\end{proof}

This reduction addresses cut moment sufficiency for sources with the indicated reset representation. It gives no such representation from the ordered cut inequality alone. In the general proof \eqref{eq:marks} retains the original one-letter probabilities inside dependent blocks.

\section{Growing cut losses with positive Brownian variance}\label{app:delayed}

The exact test of Proposition~\ref{prop:boundary} concerns uniform cut moments. A Brownian limit for the norm process can hold even when the second moments of the cut losses are unbounded.

\begin{proposition}\label{prop:delayed}
There is an independent identically distributed strongly irreducible proximal law in dimension two with all letters of norm one, for which
\begin{gather*}
 \sup_{k,m}\E\Delta_{k,m}^2=\infty,\qquad
 \sup_{k,m}\E\Delta_{k,m}<\infty,\qquad
 \E F_n=n\beta+O(1),\\
 \Var(F_n)/n\to v\in(0,\infty),\qquad
 \frac{F_{\lfloor nt\rfloor}-\lfloor nt\rfloor\beta}{\sqrt n}
           \ \Longrightarrow\ \sqrt v\,W(t).
\end{gather*}
At each fixed $n$, $F(w)$ and the losses at all cuts of $w$ are bounded over support words of length $n$. The statement concerns the norm process, which here equals signed total cancellation.
\end{proposition}

\begin{proof}
For a planar law $\mu$ let
\[
 D(\mu)=\sup_{k,m\ge1}\norm{\Delta_{k,m}}_2,\qquad
 d_\mu(n)=\sup_{k+m\le n}\norm{\Delta_{k,m}}_2
\]
with empty supremum zero. If $d_\mu(n)\le A(1+\log(2+n))$ and $F_1=0$, then the joining theorem gives a variance rate $v$ and a Brownian path limit by subadditivity. Since disjoint blocks are independent, \eqref{eq:rate} gives the absolute-constant estimate
\begin{equation}\label{eq:logapprox}
 \left|\sqrt v-\sd(F_L)/\sqrt L\right|
       \le K A(1+\log(2+L))/\sqrt L.
\end{equation}
A bounded first moment of the losses gives $\E F_n=n\beta+O(1)$ by doubling the means using first moments. We construct the logarithmic bound with $A$ independent of a large prescribed $L$.

\emph{A family of letters.}
Let $U$ rotate by an irrational multiple of $\pi$, fix a unit vector $e$ and let $u_k$ be perpendicular to $U^ke$ with unit length. Write
\[
 P_v(z)=vv^*+z(I-vv^*),\quad
 A(t)=P_e(e^{-t}),\qquad B_k(t)=P_{u_k}(e^{-t}).
\]
As $U^{-k}u_k\perp e$ in dimension two, $U^{-k}B_k(t)U^kA(t)=e^{-t}I$. The word with product $B_k(t)U^kA(t)$ has norm $e^{-t}$, and the cut immediately before $B_k(t)$ has loss $t$.

Begin with $\mu_0$ assigning probabilities $1/2,1/4,1/4$ to $U,P_e(z_0),I$. Choose $0<z_0<1$ transcendental over the countable field generated by the rotation and direction entries. We will transfer small masses from the identity to pairs $A(t),B_k(t)$, retaining total transferred mass at most $\delta<1/8$ and
$\E\sqrt{N}\le1+\E_{\mu_0}\sqrt N$. The rotation rules out a finite invariant line family and $P_e(z_0)$ has a simple strictly dominant eigenvalue, so the minimum rank is one.

For small enough fixed $\delta$ the block estimates of \secnum{sec:tails} hold with common constants on this class. Indeed $a=1$ at rank one. Choose the tests with slack at $\mu_0$ and then choose $\delta$ so small that the change in a fixed $l$-word law in total variation, at most $l\delta$, fits the slack. The proof uses only the fixed-length tests after that choice. Consequently the large-$t$ bounds and the exponential separation are uniform. Since $\E\min(N,N')\le(\E\sqrt N)^2$, the mean losses are uniformly bounded.

\emph{Continuity on a finite trial family.}
When the finite list of letters and their probabilities vary continuously in a compact parameter set in this class with uniformly bounded inverses, $D(\mu)$ is continuous. Here is a direct verification. For an interval $[i,j]$ denote its log norm by $F_{i,j}$ with zero for the empty interval, and set, for $i<j$,
\[
 R_{i,j}=F_{i,j}-F_{i+1,j}-F_{i,j-1}+F_{i+1,j-1},
 \qquad R_{i,i}=F_{i,i}.
\]
On normalizing the interior product $G$ to norm one, the mixed difference for end letters $A,B$ becomes
\[
       \log\norm{BGA}-\log\norm{BG}-\log\norm{GA}+\log\norm G .
\]
This vanishes for rank-one $G$, by factorization. It is uniformly Lipschitz on the norm-one sphere because all arguments of the logarithms are bounded below by the corresponding products of least stretches. The distance to a norm-one rank-one matrix is $s_2(G)$. By \eqref{eq:singgap} and boundedness, $\norm{R_{i,j}}_2\le K e^{-c(j-i)}$ for lengths at least three, with constants allowed to depend on this compact family.

Summing $R_{i,j}$ over all subintervals of a word recovers its log norm by telescoping. Thus a cut loss is minus the sum over intervals crossing that cut. On the same two-sided path, truncating both half lengths to at most $m$ removes only intervals of length greater than $m$, at most $l-1$ of length $l$. The change in $L^2$ norm is bounded by $\sum_{l>m}(l-1)K e^{-c(l-1)}$ for $m\ge2$. Therefore $D$ is a uniform limit of finite maxima of continuous cut norms, proving continuity. No continuity with unbounded inverses is invoked.

\emph{Choosing the atoms.}
Write $D_0=D(\mu_0)<\infty$. At step $j\ge1$ choose a finite law $\mu_j$ with
\begin{equation}\label{eq:band}
               D_0+j<D(\mu_j)<D_0+j+1/4 .
\end{equation}
Choose an integer horizon $M_j\ge\max(L,2^j,M_{j-1})$, starting with $M_0=1$, including all earlier witness lengths specified below. Require the changes in each cut norm and each log-norm standard deviation through length $M_j$ to be at most $2^{-j}$. Require the new $z_j=e^{-t_j}$ to be transcendental over the initial field enlarged by $z_0,\ldots,z_{j-1}$.

In the previous alphabet enlarged by $ee^*$ no product vanishes. Indeed for every word product $W$ of the invertible letters the scalar $e^*We$ is a polynomial in the chosen parameters. Setting all parameters to one gives $e^*U^k e\ne0$, where $k$ counts rotations. Algebraic independence proves nonvanishing. Apply this between consecutive occurrences of $ee^*$ and use invertibility at the ends. There is thus a positive minimum product norm through $M_j$ on this finite enlarged alphabet. By continuity half this lower bound persists if any occurrences of the projection are replaced by either of two matrices sufficiently close to it. By density of irrational rotations choose $k=k_j>M_j$ strictly increasing with the line of $u_k$ sufficiently close to that of $e$, also within $1/j$ in projection norm. Choose $T_j\ge j$ so that both new letters $A(t),B_k(t)$ lie in that neighborhood for all $t\ge T_j$.

Give each new letter probability $p>0$ from the identity, obtaining a trial law $\mu(p,t)$. Couple by replacing a suitable fraction of identity letters. The probability of at least one change through $M_j$ is at most $2M_jp$. All the short log norms and cut losses are bounded uniformly over $t\ge T_j$ by the previous paragraph. The $L^2$ triangle inequality and the infimum characterization of standard deviation therefore give the required $2^{-j}$ changes when $p$ is small. At $t=T_j$ the continuity just proved, including at $p=0$, gives $D(\mu(p,T_j))<D_0+j$ for small $p$.

Put $T^*=(D_0+j+1)2^{k/2}/p$. Further decrease $p$ so $T^*>T_j$, $2p<\delta 2^{-j}$ and $2p\sqrt{T^*}<2^{-j}$. This is possible since $k$ is fixed at this stage. The whole trial interval then stays in the uniform class, using the sum of the preceding budgets. At $T^*$ the special word has probability at least $p^2 2^{-k}$ and loss $T^*$, so $D(\mu(p,T^*))\ge D_0+j+1$. On the compact interval $[T_j,T^*]$ the inverses are bounded. Continuity gives a nonempty open set of choices satisfying \eqref{eq:band}. Avoid the countably many algebraic exclusions there to choose $t_j$. Fix a finite witness cut with norm greater than $D_0+j$ and include its length in all subsequent horizons.

\emph{Passage to the limit.}
The limiting law $\mu$ retains positive identity mass. Its only additional accumulation matrix in the full matrix space is $ee^*$ since $t_j\ge j$ and the axes converge as lines. The polynomial argument again excludes zero products in the compact closure at every fixed length. This bounds log norms and cut losses there and gives convergence of their moments at fixed lengths by weak convergence on this compact set. Each witness retains norm at least $D_0+j-2^{-j}$, so $D(\mu)=\infty$. Yet for $n\ge2$ compare with stage $j=\lceil\log_2 n\rceil$. All later changes through $n$ total at most $2^{-j}$. Thus
\[
 d_\mu(n)\le D_0+j+1/4+2^{-j}\le A(1+\log(2+n))
\]
with $A$ independent of $L$. The common mean bound persists.

Finally $\mu_0$ has positive variance rate $v_0$ by \eqref{eq:kernel}. The identity forces a possible spectral slope to be zero, whereas the product $P_e(z_0)U P_e(z_0)$ has norm strictly less than one. Equality of norm would require $U$ to preserve the top line of $P_e(z_0)$. Choose $L$ before the construction so large that
\[
 \frac{\sd_{\mu_0}(F_L)}{\sqrt L}>\frac34\sqrt{v_0},\qquad
 \frac{1+K A(1+\log(2+L))}{\sqrt L}<\frac14\sqrt{v_0}.
\]
The total change in standard deviation at length $L$ is at most one. Equation~\eqref{eq:logapprox} now gives $\sqrt v>\sqrt{v_0}/2$. This proves the proposition.
\end{proof}

The fixed-length bounds here cannot be extended to arbitrary vector statistics. For a unit $v\perp e$ already $\log\norm{A(t_j)v}=-t_j$ is unbounded. This construction also leaves open whether a zero rate forces a uniform word bound under bounded mean losses and logarithmic growth of their $L^2$ norms.

\section*{AI disclosure}
{\small This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed performant research and validation methods, and
oversaw the work. Astra 6.3 and generative AI assisted with mathematical
derivations, literature analysis, critique, and manuscript preparation. The
results are presented with written proofs. No human proof verification or
formalization is claimed.\par}

\end{document}